\documentclass[12pt,a4paper]{article}
\usepackage[hmargin=27mm,top=23mm,bottom=25mm]{geometry}
\usepackage{amsmath,amsthm,microtype,needspace}
\usepackage[hidelinks,unicode]{hyperref}
\usepackage[T1]{fontenc}
\usepackage{newtxtext,newtxmath}

\hypersetup{pdftitle={Repeated and extreme character degrees of symmetric groups},pdfauthor={Zirun Nie},pdflang={en}}
\newtheorem{theorem}{Theorem}[section]

\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\numberwithin{equation}{section}
\AtBeginDocument{\fontsize{12bp}{19bp}\selectfont}
\begin{document}
\begin{center}
{\fontsize{18bp}{22bp}\selectfont\bfseries Repeated and extreme character degrees\\of symmetric groups\par}
\vspace{6pt}{\large Zirun Nie\par}
{\small Qiuzhen College, Tsinghua University\par}
\vspace{3pt}Version 3.0, 31 December 2026
\end{center}

\noindent\textbf{Abstract.}
We disprove Craven's conjectured polynomial upper bound for the
largest multiplicity $m(n)$ of an irreducible character degree of
the symmetric group. For absolute $c>0$ and $c_*=0.566585\ldots$,
\[
 \exp((c_*-o(1))\sqrt n)\le m(n)\le p(n)\exp(-c\sqrt n),
\]
where $p(n)$ is the number of partitions of $n$. In contrast,
the multiplicity of the largest degree is at most
$\exp(O((\log n)^{8}))$. We obtain this bound by balancing
integer roundings on disjoint intervals and recursively refining
the exceptional intervals. The lower bound for $m(n)$
comes from counting possible products of hook lengths through
their prime exponents. The upper bound uses an anti-concentration
theorem for many shifted products of the same two sequences of
independent bits. Exponentially many characters can agree on a
growing symmetric subgroup. For $0\le\gamma\le1/2$ the
number of distinct degrees within logarithmic loss $n^\gamma$
of the maximum is $\exp(n^{(1+\gamma)/3+o(1)})$. The count is
$\exp(n^{1/3+o(1)})$ even for loss $1/\log n$. For
$0<\gamma<1/2$ the logarithm of the count is bounded above
and below by constant multiples of $n^{(1+\gamma)/3}$.
These statements settle
Craven's Conjectures 3.5, 3.6 and 4.2. We also give polynomial
bounds for multiplicities of generic unipotent degrees and
determine the logarithmic asymptotic for the number of distinct
conjugacy class sizes.

\section{Character degrees and their multiplicities}

Let $f^\lambda=\chi^\lambda(1)$ be the degree of the irreducible
complex character of $\mathfrak S_n$ indexed by a partition
$\lambda$ of $n$. Put
\[
  m(n)=\max_d\#\{\lambda\vdash n:f^\lambda=d\}.
\]
Craven proved that $m(n)$ tends to infinity \cite{Hooks} and later
gave the lower bound $n^{1/7}$ for all large $n$
\cite[Theorem~E]{Growth}. He conjectured a polynomial upper
bound \cite[p.~875, Conjecture~F]{Growth}, numbered
Conjecture~E in the preprint. Our bounds give
$\log m(n)=\Theta(\sqrt n)$ and also
$\log(p(n)/m(n))=\Theta(\sqrt n)$.

\begin{theorem}\label{th:main}
Put
\[
 c_*=\left(8\int_0^{-\log(e^{1/2}-1)}
                        \frac{v}{1+e^v}\,dv\right)^{1/2}.
\]
Fix $0\le a<\sqrt{8c_*}$ and let $m\ge1$ be an integer with
$m\sqrt{\log n}/n^{1/4}\to a$. For every sufficiently large $n$
there is a family of at least
\[
          \exp\left(\left(c_*-\frac{a^2}{8}-o(1)\right)\sqrt n\right)
\]
distinct irreducible characters of $\mathfrak S_n$ with the same
restriction to $\mathfrak S_m$. They can be chosen to remain
irreducible and pairwise distinct on $\mathfrak A_n$.
\end{theorem}

Taking $m=1$ gives the lower bound for $m(n)$. For a fixed
subgroup, or for a fixed finite set of cycle types with fixed
points appended, this resolves both coincidence conjectures
in \cite[Conjectures~3.5 and 3.6]{Craven}. It retains the
irreducibility requirement in \cite[Theorem~1.1]{Craven}.

The distinction between a multiset and its product is essential.
For example two hooks of lengths $2$ and $6$ and two of lengths
$3$ and $4$ have the same product. A construction that requires
identical multisets misses all coincidences of this kind.
In Section~\ref{sec:generic} we show that any family with the same
hook multiset has polynomial size. For the product alone we can
pack exponentially many diagrams into a single value.
In a square with total boundary length $L\asymp\sqrt n$ there
are only about $L/\log L$ prime exponents to specify. A naive
range of order $L$ per exponent costs about $L$ natural units of
information, more than the $L\log2$ available in a binary word.
For most primes a concentration estimate halves this cost. We
choose the distribution of the word to make the gain explicit
and keep it after correcting the area to exactly $n$.

\begin{theorem}\label{th:upper}
Let $K\subset(0,\infty)$ be compact. For $\beta\in K\cup\{0\}$
give each irreducible character probability proportional to its
degree to the power $\beta$. In both $\mathfrak S_n$ and
$\mathfrak A_n$ the probability of any one degree is at most
$\exp(-c_K\sqrt n)$ for all sufficiently large $n$.
\end{theorem}

At $\beta=0$ this proves the upper bound for $m(n)$ and gives at
least $\exp(c\sqrt n)$ distinct degrees. The main difficulty is
that the exponent of a prime records many pairs of boundary sites
and the pairs for different primes share most of their sites.
Theorem~\ref{th:shifted} estimates the joint law of these sums
even in the presence of arbitrary affine terms. Its proof uses
the ordering of shifts to separate the dependence on earlier
bits from a matrix of later coefficients with many effective
singular values. Section~\ref{sec:primes} proves the stronger
Theorem~\ref{th:valuations} for prime exponents modulo a common
power of two.

Pak, Panova and Yeliussizov \cite[Remark~4.2]{PPY} ask whether
the multiplicity of the largest degree is bounded. A diagram of
largest degree is already close to a common limit shape, but
even a small displacement from this shape permits many choices
of integer heights. Theorem~\ref{th:largest-atom} gives a
quasipolynomial bound, improving the $\exp(O(n^{11/36}))$
bound in \href{https://github.com/GhoulRabbit/symmetric-character-degree-multiplicities/tree/v2.0}{version 2.0}.
The key is to preserve each rank exactly in a comparison of two
nearby diagrams. An error of even one box would make the
estimate ineffective at the maximum.

Theorem~\ref{th:high} determines the exponent for the number of
distinct degrees near a maximum. The upper bound encodes deviations
from a common rounding rule by recursive bisection. For small
losses we compare two diagrams at once. Rounding their midpoint
in opposite directions preserves the total rank, and a single
change of rounding direction in a long gap keeps the individual
rank errors small. For the lower
bound, a scale $m$ gives order $\sqrt n/m$ possible local moves
at cost $O(1/m^2)$ each. Prescribing
prime divisors of mixed ratios then distinguishes the resulting
degrees. This proves \cite[Conjecture~4.2]{Craven} and gives
the analogous estimates for spin degrees. Section~\ref{sec:generic}
answers \cite[Question~3.8]{Craven} on generic unipotent degrees
of general linear groups. Section~\ref{sec:classes} gives a
two-term estimate for the logarithm of the average multiplicity
of a class size, as suggested after \cite[Conjecture~3.4]{Craven},
for the symmetric and alternating groups.

\section{The number of possible hook products}

\subsection{Boundary words with a prescribed area}

Take an even integer $L$ and write $r=L/2$.
A binary word $\eta=(\eta_0,\ldots,\eta_{L-1})$ with $r$ ones
encodes a partition in the $r$ by $r$ square. If the occupied
positions in decreasing order are $x_i$, put
$\lambda_i=x_i-r+i$. Its size and its hooks are
\begin{equation}\label{eq:word}
 |\lambda|=\sum_j j\eta_j-\binom r2,\qquad
 \{h(u):u\in\lambda\}
     =\{j-i:i<j,\ \eta_i=0,\ \eta_j=1\}
\end{equation}
as multisets. Indeed the unoccupied positions below $x_i$ correspond
to cells in row $i$. The one for column $k$ is
$r+k-1-\lambda'_k$, at distance
$\lambda_i-k+\lambda'_k-i+1$ from $x_i$.

Set
\[
 \alpha=-2\log(e^{1/2}-1),\qquad
 \psi(u)=\frac1{1+\exp(\alpha(u-1/2))},\quad 0\le u\le1.
\]
Write $H_{\rm b}$ for binary entropy in natural units and let
\begin{align*}
 D&=\int_0^1 u\psi(u)\,du-\frac18
        =2\int_0^{1/2}\frac{v}{1+\exp(\alpha v)}\,dv,\\
 S&=\int_0^1H_{\rm b}(\psi(u))\,du
        =\log(1+e^{-\alpha/2})+2\alpha D.
\end{align*}
The second equality for $S$ follows by integrating
$\log(1+e^{-\alpha v})$ by parts.
The constant in Theorem~\ref{th:main} is
\[
 c_*=\frac{S-1/2}{\sqrt D}=2\alpha\sqrt D
    =\left(8\int_0^{\alpha/2}\frac{v\,dv}{1+e^v}\right)^{1/2}
    =0.566585\ldots .
\]
This choice maximizes $(S-1/2)/\sqrt D$ in the family of
nonnegative slopes. Indeed $S'=\alpha D'$, $D'<0$, and the
derivative changes sign where $\log(1+e^{-\alpha/2})=1/2$.

Choose $L$ to be the nearest even integer to $\sqrt{n/D}$.
Start with independent bits of means $\psi((j+1/2)/L)$. The
expected number of ones is $r$ by symmetry and the expected
first moment is $n+\binom r2+O(L)$ by a Riemann sum.
With probability tending to one both deviations from these
targets are at most $C\sqrt L\log L$ and $CL^{3/2}\log L$,
respectively, by the variance bounds $O(L)$ and $O(L^3)$.
The negative log probability of every word in this event is
$LS+o(L)$ uniformly. This follows since the log odds are affine
in $j/L$, and the mean negative log probability is the sum of
the individual entropies.

We impose two further events of probability tending to one.
First, at every separation $1\le h\le L/2$ there are at least
$cL$ pairs of each of the types $01$ and $10$, read from left
to right. Indeed all bit probabilities stay bounded away from
zero and one. Each count has expectation bounded below by a
constant times $L$ and changes by at most two on changing a bit.
The bounded differences inequality and a union bound suffice.

Second, for every prime $p>L/\log^2 L$ up to $L$, let
\[
 T_p(\eta)=\sum_{\substack{0\le i<j<L\\p\mid(j-i)}}
                              (1-\eta_i)\eta_j .
\]
For large $L$ we have $p^2>L$. Thus on a word encoding a diagram
this is exactly the exponent of $p$ in its hook product.
One bit affects at most $2L/p\le2\log^2 L$ terms, so with probability
tending to one
\begin{equation}\label{eq:concentration}
   |T_p-\mathbb E T_p|\le\sqrt L\log^3 L
\end{equation}
simultaneously for these primes. Indeed the exceptional probability
for each prime is at most $2\exp(-c\log^2 L)$.

We now repair each of the $\exp(LS-o(L))$ words in the three
events. First flip at most $C\sqrt L\log L$ bits to prescribe
the count $r$. The first moment still differs from its target by
$O(L^{3/2}\log L)$. Use exchanges at separation $L/2$ until
the remaining absolute difference is less than $L/2$, then a
single exchange at exactly that separation if required.
The directional pairs are available throughout, since changing
one bit destroys at most two pairs at each fixed separation.
At most $O(\sqrt L\log L)$ sites change. Fix any deterministic
order of choices. Hamming balls of this radius have size
$\exp(o(L))$, so we retain at least $\exp(LS-o(L))$ distinct
partitions of exactly $n$.

Discard the self-conjugate diagrams. Their words equal their
reversals with the bits complemented, so there are at most
$2^{L/2}$ of them. Since $S>1/2$, this leaves the exponential
estimate unchanged. Keep only one member of each remaining
transpose pair, losing at most a factor of two. The corresponding
characters restrict to distinct irreducible characters of
$\mathfrak A_n$ by the usual index-two branching rule.

\subsection{Compression by prime exponents}

The repair enlarges the window in \eqref{eq:concentration} by
at most a constant factor. Consequently the list of exponents
of the large primes has at most
\[
   (C\sqrt L\log^3 L)^{\pi(L)}
                 =\exp\big((1/2+o(1))L\big)
\]
possibilities by the prime number theorem. Every exponent of a
smaller prime is at most $n\log_2 L$. Even allowing them all to
vary independently adds at most
$O((L/\log^2 L)\log n)=o(L)$ to the logarithm of the number of
lists. The hook formula
$f^\lambda=n!/\prod_{u\in\lambda}h(u)$ now gives a common degree
on at least
\[
          \exp\big((S-1/2)L-o(L)\big)
               =\exp\big((c_*-o(1))\sqrt n\big)
\]
partitions. The square can have area larger than $n$.
Its side was chosen to balance the entropy of the words against
the cost of specifying their hook products.

\section{Coincidence on growing symmetric groups}
\label{sec:restrict}

Within the family of equal degree, record the integers
\[
           B_j=\sum_{i=1}^{r}\binom{x_i}{j},
                           \qquad 1\le j\le m.
\]
They determine $\sum_i x_i^k$ for $0\le k\le m$ by the change of
polynomial basis. We show that the character restricted to
$\mathfrak S_m$ is then determined.

For a cell in row $i$ and column $s$ its content is $s-i$.
For $0\le k<m$, the sum of $k$th powers of contents is determined
by the recorded data. Take a polynomial $A$ of degree $k+1$ with
$A(z)-A(z-1)=z^k$. Summation over rows gives
\[
        \sum_{i=1}^r\big[A(x_i-r)-A(-i)\big].
\]
The Jucys--Murphy elements $J_s=\sum_{i<s}(i\,s)$ have the
tableau contents as their simultaneous eigenvalues in Young's
basis \cite{OV}. Thus $\sum_{s=1}^n J_s^{j-1}$ acts by a known
scalar for $2\le j\le m$. This sum is central, since it is scalar
on every irreducible representation.

Induct on the number $j$ of moved points to recover the scalars
of the individual class sums. The expansion of
$\sum_s J_s^{j-1}$ has leading term the sum of all $j$-cycles.
Indeed a product of $j-1$ transpositions with common largest
letter $s$ has support $j$ precisely when the other letters
are distinct, and each such cycle has exactly one such expression.
All other terms have smaller support. For a type with more than
one nontrivial cycle multiply the class sums of its constituent
cycles. The terms of full support are a known positive multiple
of the desired class sum, since full support forces disjointness.
All smaller terms are already known. This proves the induction,
starting with the identity. Taking traces and dividing by the
class sizes recovers the character values because the degrees
also agree.

Finally, for $1\le m\le L/2$, the logarithm of the number of
possible records is at most
\begin{align}
 \sum_{j=1}^m\log\left(1+r\binom Lj\right)
     &\le\frac{m^2}{2}\log(L/m)+O(m^2+m\log L).
                   \label{eq:momentcost}
\end{align}
Use $\binom Lj\le(eL/j)^j$ and
$\sum_{j\le m}j\log(m/j)=O(m^2)$. If
$m=(a+o(1))n^{1/4}/\sqrt{\log n}$ for fixed $a>0$,
the right side is $(a^2/8+o(1))\sqrt n$.
For $a=0$ the cost is $o(\sqrt n)$ by the same inequality.
A further pigeonhole argument proves Theorem~\ref{th:main}.
For a fixed list of permutations take $m$ at least the largest
support in the list. Conjugating each permutation into
$\mathfrak S_m$ then gives equality at all specified cycle types.

\section{A small-ball estimate with offsets depending on the past}

Write $\|u\|_{\mathbb T}$ for distance to the nearest integer.
For a real matrix write $\|\cdot\|_*$ for the sum of its singular
values and $\|\cdot\|_F$ for their Euclidean norm. Use natural
logarithms for all entropies.

\begin{lemma}\label{lem:causal-phase}
Let $P$ be a product law on $s\le N$ bits $x_i$, with
success probabilities $p_i\in[\rho,1-\rho]$. A matrix $A$ with
$s$ columns and at most $N$ rows has row and column norms at most
$1/4$ and nuclear norm at least $dN$. For each row $j$ let
$1\le k_j\le s+1$ satisfy $A_{ji}=0$ for $i<k_j$, and let $b_j$ be an arbitrary
function of $x_i$ for $i<k_j$. Then for $c=c(\rho,d)>0$,
\[
 P\left\{\sum_j\|(Ax)_j+b_j\|_{\mathbb T}^2\le cN\right\}
      \le e^{-cN}.
\]
\end{lemma}
\begin{proof}
For $L\ge 2/d$ write $A=B+C$, retaining in $B$ only singular
values at most $L$. Its row and column norms do not increase and
$\|C\|_*\le\|A\|_F^2/L\le N/L$, so $\|B\|_F^2\ge d^2 N/4$.
Writing $B^+_{ji}=B_{ji}\mathbf1_{\{i\ge k_j\}}$, we have
\[
 \|A\|_F\|B^+\|_F\ \ge\ \langle A,B^+\rangle
       =\langle A,B\rangle=\|B\|_F^2,
 \qquad \|B^+\|_F^2\ge d^4N/16 .
\]
We show for any deterministic vector $w$ that
\[
 P\left\{\sum_j\sin^2(\pi((Bx)_j+b_j+w_j))\le\gamma N\right\}
       \le e^{-\eta N/L^2}
\]
for positive $\gamma,\eta$ depending only on $\rho,d$.
If this fails, condition $P$ on the displayed event to get a law
$\nu$ of relative entropy $D<\eta N/L^2$. Write
$q_i=\mathbb E_\nu(x_i\mid x_1,\ldots,x_{i-1})$ and
$\delta_i=q_i-p_i$. The relative entropy chain rule and Pinsker's
inequality give $\mathbb E_\nu\|\delta\|_2^2\le D/2$.
Changing $x$ to $x-\delta$ in $Bx$ while keeping the original
$b_j$ thus gives
\[
 \mathbb E_\nu\sum_j\sin^2(\pi((B(x-\delta))_j+b_j+w_j))
        \le 2\gamma N+\pi^2 L^2 D.
\]

For the reverse inequality put
$g_u(z)=(1-u)e^{-2\pi iuz}+u e^{2\pi i(1-u)z}$.
For $|z|\le1/4$,
\[
 |g_{p_i}(z)|\le e^{-c_\rho z^2},\qquad
 |g_u(z)-g_v(z)|\le C z^2|u-v|\quad(0\le u,v\le1).
\]
The second estimate follows by differentiating in $u$: both the
constant and linear terms in $z$ cancel. For row $j$, the phase
$(B(x-\delta))_j+b_j+w_j$ is the sum of a term measurable before
$k_j$ and $\sum_{i\ge k_j}B_{ji}(x_i-q_i)$. Condition on the bits
from last to first and replace the resulting $g_{q_i}(B_{ji})$
by $g_{p_i}(B_{ji})$ one at a time. Each replacement costs at most
$CB_{ji}^2\mathbb E_\nu|\delta_i|$ in the expected complex
exponential, since subsequent factors have already been replaced
by constants of modulus at most one. Its modulus is therefore at most
\[
  \exp\left(-c_\rho\sum_{i\ge k_j} B_{ji}^2\right)
     + C\sum_{i\ge k_j}B_{ji}^2\mathbb E_\nu|\delta_i| .
\]
Using $\sin^2(\pi z)=(1-\Re e^{2\pi iz})/2$ and the row and column
norm bounds, the expected sum of squares is at least
$c'_\rho\|B^+\|_F^2-C\sqrt{ND}$. This contradicts the previous
upper bound when $\gamma,\eta$ are sufficiently small.

Choose $\varepsilon>0$ with $4\pi^2\varepsilon^2<\gamma$.
Since $\|x\|_2\le\sqrt N$, the possible $Cx$ lie in an ellipsoid
with semiaxes $\sigma\sqrt N$ for singular values $\sigma>L$.
Packing disjoint balls in its double gives an
$\varepsilon\sqrt N$-net of log size at most
$H_L=\sum_{\sigma>L}\log(4\sigma/\varepsilon)$.
Summing first over $2^l<\sigma$ gives
\[
 \sum_{l\ge1}\frac{4^l}{l}H_{2^l}
      \le C_\varepsilon\sum_\sigma\sigma^2\le C_\varepsilon N .
\]
As the harmonic series diverges, some $L=2^l\ge2/d$ bounded solely
in terms of $\rho,d$ satisfies $H_L\le\eta N/(2L^2)$.
If the event in the lemma holds with $c\le\varepsilon^2$, the
corresponding sine sum for a net point $w$ within
$\varepsilon\sqrt N$ of $Cx$ is at most $4\pi^2\varepsilon^2N$.
A union bound over the net completes the proof.
\end{proof}

\section{Simultaneous anti-concentration of shifted products}

The next result uses about $N/\log N$ integer statistics to detect
an exponential number of possible outcomes. The same input bit
occurs in many statistics. We separate scales in the dual variables
so that a positive proportion of the information comes from
coefficients involving bits yet to be read.

\begin{theorem}\label{th:shifted}
Fix $\kappa,\rho>0$. Let $I,J$ be sets of at most $N$ integers each
and $S$ a set of $m$ distinct integers, $1\le m\le N$, with
$|(I+p)\cap J|\ge\kappa N$ for each $p\in S$.
Let $x_i$, $i\in I$, and $y_j$, $j\in J$, be
mutually independent bits with probabilities in $[\rho,1-\rho]$.
For arbitrary affine functions $L_p$ with integer coefficients put
\[
   Z_p=L_p(x,y)+\sum_{j-i=p}x_i y_j,\qquad
   Q=2^{\lceil\log_2 N\rceil}.
\]
Every atom of $(Z_p\bmod Q)_{p\in S}$ has probability at most
$\exp(-c\min\{N,m\log N\})$ for all large $N$, with $c>0$
depending only on $\kappa,\rho$.
\end{theorem}

\begin{proof}
Let $\theta_p$ be independent uniforms on
$\{0,1/Q,\ldots,(Q-1)/Q\}$, independent of $x$, and put
$\theta_p=0$ outside $S$. Fourier inversion and averaging first
over $y$ bound every atom by
\begin{equation}\label{eq:tiltnormal}
 M=\mathbb E_{\theta,x} e^{-c_\rho E(\theta,x)},\qquad
 E(\theta,x)=\sum_{j\in J}\left\|
     b_j(\theta)+\sum_{i\in I}\theta_{j-i}x_i\right\|_{\mathbb T}^2 .
\end{equation}
Here $b_j(\theta)$ is the coefficient of $y_j$ in
$\sum_p\theta_p L_p$, linear in $\theta$. We used
$|1-r+re^{2\pi i u}|\le e^{-c_\rho\|u\|_{\mathbb T}^2}$
for $r\in[\rho,1-\rho]$.

If $m<\sqrt N$, work first modulo $Q'=2^{\lfloor(\log_2 N)/8\rfloor}$,
which divides $Q$. For each nonzero frequency vector on this
smaller grid let $p$ be the largest shift with $\theta_p\ne0$.
For $j\in(I+p)\cap J$ the phase in row $j$ involves $x_{j-p}$
and bits of larger index only. The two possible phases as
$x_{j-p}$ varies are separated by at least $1/Q'$ modulo one.
Thus the conditional mean of its exponential energy factor given
all larger bits is at most $1-c_\rho'/(Q')^2$. Discard the other
rows and integrate the bits in increasing order of index. Including
the zero frequency gives an atom bound
$(Q')^{-m}+\exp(-c_{\rho,\kappa}N/(Q')^2)$ as required.

Assume now $m\ge\sqrt N$. Suppose for a contradiction that
\[
     -\log M=o(\min\{N,m\log N\})
\]
along some sequence with $N\to\infty$.
Write $P$ for the original law of $x$, $U$ for that of $\theta$,
and $\mu$ for the joint law tilted by $e^{-c_\rho E}/M$. Then
\begin{equation}\label{eq:tiltdef}
 D_{\rm KL}(\mu\Vert P\otimes U)+c_\rho\mathbb E_\mu E
                         =-\log M=o(\min\{N,m\log m\}).
\end{equation}

\subsection*{An ordering of the dual bits}
Write $D=\log_2 Q$ and $\theta_p=\sum_{l=1}^D2^{-l}\theta_{p,l}$
in bits. A bit in place $l$ contributes on the squared scale $4^{-l}$.
Let $r(p)$ denote the rank of $p$ among the shifts in increasing
order, starting at one. Fix a small absolute $a>0$.
Read all bits in decreasing order of
\[
                           r(p)-a4^l/\log m,
\]
breaking ties deterministically. Write $\Delta_{p,l}$ for $\log2$
minus the conditional entropy under $\mu$ of $\theta_{p,l}$ given
$x$ and all preceding bits. By \eqref{eq:tiltdef} and the chain rule
$\sum_{p,l}\Delta_{p,l}=o(m\log m)$.

For an integer $0\le b\le m/2$ let $V$ consist of all bits
with priority strictly above $b$. Write $B$ for the $b$th
smallest shift, with $B=-\infty$ for $b=0$. For each $p>B$,
let $h=h(p)$ be the first bit outside $V$, so
\[
       \frac{a}{4(r(p)-b)\log m}<4^{-h}
           \le\frac{a}{(r(p)-b)\log m}.
\]
Indeed $h$ is the first index with $a4^h/\log m\ge r(p)-b$,
and $1<h\le D$ for all large $N$. Put $S_h=\{p>B:h(p)=h\}$.
We can choose $b$ so that
\begin{align}
  0<c_0\le W_*&=\sum_h4^{-h}|S_h|\le1/64,
                                    \label{eq:cutmass}\\
  D_*&=\sum_h4^{-h}\sum_{p\in S_h}\sum_{l=h}^D
                  2^{h-l}\Delta_{p,l}=o(1).\label{eq:cutdef}
\end{align}
Indeed $W_*$ is bounded above and below by absolute positive
multiples of $a$ for every such $b$, by the harmonic sum over
$1\le r(p)-b\le m-b$. Take $a$ sufficiently small.
For $b$ uniform, a given $p$ belongs to $S_h$ with probability
at most $2a4^h/(m\log m)$ by counting possible positive integers
$r(p)-b$. Thus
$\mathbb E_b D_*\le(4a/(m\log m))\sum_{p,l}\Delta_{p,l}=o(1)$.

\subsection*{Two copies with a common initial segment}
Draw $(x,V)$ from $\mu$, then draw $\theta,\theta'$ independently
given $(x,V)$ from their conditional law. Denote the resulting law
by $\nu$. Both pairs with $x$ still have law $\mu$. Furthermore
\begin{equation}\label{eq:jointinformation}
   \mathbb E_\nu D_{\rm KL}(\nu(x\mid\theta,\theta')\Vert P)=o(N).
\end{equation}
Indeed the left side is $D_{\rm KL}(\mu_x\Vert P)+I_\nu(x;\theta,\theta')$.
Since $V$ is a function of either array and the two arrays are
independent given $x,V$, the mutual information is bounded by
$I_\mu(x;V)+2I_\mu(x;\theta\mid V)\le2I_\mu(x;\theta)$.
Now use \eqref{eq:tiltdef}.

For $p\in S_h$ put $\alpha_p=\theta_p-\theta'_p$.
We may couple these coefficients to independent symmetric variables
$\alpha_p^0$ satisfying
\begin{equation}\label{eq:ideal}
 |\alpha_p^0|\le2^{1-h},\quad
 \mathbb E(\alpha_p^0)^2\ge 4^{-h}/2,\qquad
 \mathbb E\sum_{p>B}|\alpha_p-\alpha_p^0|^2=o(1).
\end{equation}
For each copy generate all bits after the cut in the same order
as before, given $x,V$. Use a fresh independent uniform for each
conditional probability, comparing the same uniform to $1/2$
to obtain an ideal bit. The ideal coefficients are the differences
of the ideal suffixes starting at bit $h$ at each $p\in S_h$.
The first two bounds follow by independence. At bit $(p,l)$ the
mean probability of a mismatch is at most
$\sqrt{\Delta_{p,l}/2}$ by Pinsker's inequality and Jensen's
inequality. Thus the mean square error at $p$ is at most
\[
      C4^{-h}\sum_{l=h}^D2^{h-l}\sqrt{\Delta_{p,l}}
\]
by weighted Cauchy--Schwarz. The sum over $p$ is at most
$C\sqrt{W_*D_*}=o(1)$.

\subsection*{The future coefficients}
Read $x_i$ in decreasing order of $i$. For row $j$, the shifts
$p=j-i\le B$ use only the initial segment $i\ge j-B$.
The remaining terms in $E(\theta-\theta',x)$ have matrix
\[
 A=\sum_{p>B}\alpha_p T_p,\qquad
        (T_p)_{ji}=\mathbf1_{\{j-i=p\}},
\]
where the sum ranges over $S$. These partial permutation matrices
have disjoint supports. Every row and column of $A$ has norm at
most $1/4$ since $\sum_{p>B}|\alpha_p|^2\le4W_*$. We claim that
with probability bounded below under $\nu$,
\begin{equation}\label{eq:nucmass}
                           \|A\|_*\ge dN
\end{equation}
for a fixed $d>0$. Replace the coefficients by $\alpha_p^0$ to
form $A_0$. By \eqref{eq:ideal},
$\mathbb E\|A-A_0\|_F^2=o(N)$, hence the mean nuclear norm of the
difference is $o(N)$. On the other hand
\[
 \mathbb E\|A_0\|_F^2\gg_\kappa N,\qquad
 \mathbb E\operatorname{tr}((A_0^{\mathsf T}A_0)^2)=O(N).
\]
The first uses $\|T_p\|_F^2\ge\kappa N$ and \eqref{eq:cutmass}.
In the second expansion only indices occurring in pairs or four
times contribute. Each trace has modulus at most $N$ and the
sum of the absolute coefficient expectations is $O(W_*^2)$.
Since $\|A_0\|_F^2\le N$, with probability bounded below it is
at least $cN$ while the fourth-power sum is at most $CN$.
H\"older's inequality for the singular values gives
$\|A_0\|_*\ge\|A_0\|_F^3/
\sqrt{\operatorname{tr}((A_0^{\mathsf T}A_0)^2)}$, proving the claim.

Fix $\theta,\theta'$ satisfying \eqref{eq:nucmass}.
Lemma~\ref{lem:causal-phase} applies to $E(\theta-\theta',x)$, with the
contributions from $p\le B$ absorbed into the initial-segment
offsets. Under $P$ the probability of $E(\theta-\theta',x)\le cN$
is at most $e^{-cN}$. By \eqref{eq:jointinformation} and
$D_{\rm KL}(P_1\Vert P_0)\ge P_1(E')\log(1/P_0(E'))-\log2$
for any event $E'$, the $\nu$-probability that both
\eqref{eq:nucmass} and $E(\theta-\theta',x)\le cN$ hold tends to zero.
But $E(\theta-\theta',x)\le2E(\theta,x)+2E(\theta',x)$
has expectation $o(N)$ under $\nu$ by \eqref{eq:tiltdef}.
This contradicts \eqref{eq:nucmass} with positive probability.
\end{proof}

\section{The multiplicity of a degree}
\label{sec:primes}

Write $t=\sqrt n$ and let $\mathbb P_{n,\beta}$ weight partitions
of $n$ proportionally to $(f^\lambda)^\beta$, including the uniform
law at $\beta=0$. Fix a compact interval $K\subset(0,\infty)$.

\begin{theorem}\label{th:valuations}
Let $\mathcal P$ be the primes in $[t,6t/5]$ and put
$N=\lceil2t\rceil$, $Q=2^{\lceil\log_2 N\rceil}$.
Uniformly for $\beta\in K\cup\{0\}$, every atom of
$(\nu_p(f^\lambda)\bmod Q)_{p\in\mathcal P}$ has probability
at most $e^{-ct}$ for all large $n$, where $\nu_p$ denotes
the exponent of $p$. Consequently
\[
 \max_d\mathbb P_{n,\beta}(f^\lambda=d)\le e^{-c\sqrt n}.
\]
In particular the largest multiplicity of a degree is at most
$p(n)e^{-c\sqrt n}$, where $p(n)$ is the partition number.
There are at least $e^{c\sqrt n}$ distinct degrees.
\end{theorem}

Use $\eta_i=\mathbf1_{\{i=\lambda_j-j\ {\rm for\ some}\ j\ge1\}}$,
with zero parts appended. Relative to the vacuum $\mathbf1_{i<0}$,
the excess number of particles is zero and the excess first moment
is $n$. Conversely these two conditions for a finite modification of
the vacuum give a partition of $n$, by ordering the particles.
Exchanging the words $0110$ and $1001$ preserves both conditions.

We record a bound valid for any two words of fixed length $M$ with
equal particle count and first moment. Replacing one by the other
changes $\log f^\lambda$ by $O_M(1)$, uniformly in the exterior.
Indeed use
\[
 f^\lambda=n!\frac{\prod_{a<b}(x_a-x_b)}{\prod_a(x_a+R)!},
 \qquad x_a=\lambda_a-a,\quad 1\le a\le R,
\]
and let $R\to\infty$. The factorial ratio tends to one by the two
moment conditions. The internal contribution is bounded, and an
exterior particle at relative position $y$ contributes
$\sum_j d_j\log|y-j|=O_M(|y|^{-2})$ at infinity, where $d_j$ is the
difference of the words. This also shows that for two length-four
exchanges at distance $r$ the mixed difference of $\log f^\lambda$
is $O(r^{-2})$. There are no higher mixed differences.

\begin{lemma}\label{lem:matched}
Fix a sufficiently large integer $M$. For any $P\in\mathcal P$
take the pairs of starts
\[
             i,\ i+P+3,\qquad i\in M\mathbb Z\cap[0,t/10] .
\]
Except with probability $e^{-c_Mt}$, at least $c_Mt$ pairs have
one of $0110,1001$ at both starts. The constants are uniform for
$P\in\mathcal P$ and $\beta\in K\cup\{0\}$.
\end{lemma}
\begin{proof}
For $\beta=0$ take independent bits with probabilities
$(1+\exp(a(i+1/2)/t))^{-1}$, $a=\pi/\sqrt6$. Given zero excess
count and first moment $n$, the law is uniform on partitions of
$n$. The probability of the conditioning is
\[
 p(n)e^{-at}\prod_{i\ge0}(1+e^{-a(i+1/2)/t})^{-2}=e^{o(t)}
\]
by the partition asymptotic \cite{HR} and
$\int_0^\infty\log(1+e^{-ax})\,dx=\pi^2/(12a)=a/2$.
Before conditioning the pairs are independent, each with success
probability bounded below, so the exponential bound survives.

For $\beta\in K$, except with probability $e^{-ct}$ we have
$I_n=\log(n!/(f^\lambda)^2)\le At$ for a fixed large $A$.
Indeed $\sum_\lambda(f^\lambda)^2=n!$ and $p(n)=e^{O(t)}$.
The row and column lengths are then $O_A(t)$: deleting the first
row of length $r$ gives
$f^\lambda/\sqrt{n!}\le\binom nr\sqrt{(n-r)!/n!}\le(et/r)^r$,
and we may transpose. We use Nwabuisi
\cite[Proposition~3.1]{Nwa} in the following form. Put
$\rho_i=\int_i^{i+1}\pi^{-1}\arccos(y/(2t))\,dy$ in the bulk,
extending the integrand by one on the left and zero on the right.
Then on the preceding event
\[
 \sum_{b-a\ge2}\frac{1}{(b-a)^2}
      \left(\sum_{a\le j<b}(\eta_j-\rho_j)\right)^2=O_A(t).
\]

Take length-$M$ blocks at both starts of every pair. They are
disjoint for large $n$. In every block except $O_{A,\varepsilon}(t/M^2)$
of them, each prefix discrepancy about $\rho$ is at most
$\varepsilon M$ in absolute value. Indeed a larger discrepancy
persists with magnitude at least $\varepsilon M/2$ after moving
each endpoint by at most $\varepsilon M/4$ inside the prefix.
These $\gg_\varepsilon M^2$ intervals each contribute
$\gg_\varepsilon1$ to the displayed sum.

In a block with all these prefix bounds the count and relative
first moment are $pM+O(\varepsilon M)$ and
$pM^2/2+O(\varepsilon M^2+M)$ by summation by parts, with $p$
the reference density at its start. Here $M$ is fixed as $n$
grows and $p$ stays in a compact subinterval of $(0,1)$.
Both initial words $0110,1001$ can be completed by the same suffix
to these totals. Indeed, after reserving their two particles of
moment three, the sums of $k$ distinct positions in $[4,M-1]$
fill the integer interval from $4k+\binom{k}{2}$ to
$(M-1)k-\binom{k}{2}$ by successive unit moves. Its endpoints
are $p^2 M^2/2$ and $(p-p^2/2)M^2$, up to
$O(\varepsilon M^2+M)$. Choose $\varepsilon$ small then $M$ large.

Condition on all block totals and moments and the exterior.
Feasibility of the two completions depends only on these data,
so except with exponentially small probability $\gg t/M$ pairs
are feasible on both sides. Given all other pairs, each feasible
pair has probability bounded below of realizing the required
initial words by the bounded-change estimate and the fixed
number of fillings. The bound persists given just earlier pairs.
Comparison with independent Bernoulli trials proves the lemma.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:valuations}]
Fix a large integer $M>6$. By the prime number theorem one residue
class $r$ modulo $M$ contains a set $S$ of $\gg_M t/\log t$
primes from $\mathcal P$. Take the two sets of possible starts
\[
 I_0=M\mathbb Z\cap[0,t/10],\qquad
 J_0+3=(r+3+M\mathbb Z)\cap[9t/10,7t/5].
\]
For every $p\in S$ we have $I_0+p\subseteq J_0$ for large $n$.
Reveal the exterior of all four-site groups at these starts and
reveal the word in each group up to interchange of $0110,1001$.
Write $I\subseteq I_0$ and $J\subseteq J_0$ for the indices of
interchangeable groups. By Lemma~\ref{lem:matched} and a union
bound, except with probability $e^{-\Omega_M(t)}$,
\begin{equation}\label{eq:allmatches}
          l_p=|(I+p)\cap J|\ge c_Mt\qquad(p\in S).
\end{equation}

Denote the bits indicating $1001$ at starts $i\in I$ and
$j+3\in J+3$ by $v_i$ and $w_j$. All choices are possible.
For each $p\in S$ we have
\[
  \nu_p(f^\lambda)=L_p(v,w)+\sum_{j-i=p}v_iw_j
\]
for some integer-affine $L_p$. Use the factorial formula above
at a common finite $R$ large enough to include every moving group
and every nonzero part for all choices. Only the Vandermonde factors
between distinct groups can contribute mixed differences.
Within either side all distances are below $t$, and between
the sides they are below $2t$. A cross distance divisible by $p$
must therefore equal $p$. It has the form $j-i+3+b-a$ with
$0\le a,b\le3$. Since $j-i\equiv p\bmod M$ and $M>6$, this
requires $a=3,b=0$ and $j-i=p$. Both sites are occupied exactly
in the respective $1001$ words, as claimed.

We reduce to independent, possibly biased, bits while retaining
a positive fraction of the matches for every shift.
Writing the bits collectively as $x$, their conditional weights are
proportional to
\[
  \exp\left(\beta\sum_i b_i x_i+
               \beta\sum_{i<j}J_{ij}x_i x_j\right),\qquad
    |b_i|=O(1),\quad\sup_i\sum_{j\ne i}|J_{ij}|=O(M^{-2}),
\]
by the length-four change bounds and spacing.
Expand each interaction $e^{a x_i x_j}$ as its minimum over the
two possible products plus the nonnegative remainder. Choosing
the remainder marks an edge. Given the bits, the edge indicators
are independent with probabilities at most $1-e^{-|a|}\le|a|$.
For fixed $p$ the expected number of selected edges touching the
$2l_p$ endpoints of its matches is $O_K(l_p/M^2)\le l_p/16$
for sufficiently large fixed $M$. Except with probability
$e^{-c l_p}$ the number is at most $l_p/4$ by the exponential
moment bound. Each such edge removes at most two matches for $p$.
By \eqref{eq:allmatches} and a union bound, except with probability
$e^{-\Omega_M(t)}$ at least $c_Mt/2$ matches remain for every $p$.

Given the edges, freeze all bits incident to an edge. The remaining
bits are independent with probabilities in $[\delta,1-\delta]$
for a fixed $\delta>0$ since all their interaction factors have
been replaced by constants. All removed products contribute only
to the affine terms. Apply Theorem~\ref{th:shifted} on the two
remaining index sets with the same $S$. As $|S|\log N\gg_M N$,
the bound is exponential in $t$. Averaging and including the
exceptional events gives the theorem.
\end{proof}

For $\mathfrak A_n$ the same odd-prime statistics have the same
exponential bound, with a possible change of the constant. Indeed
each non-self-conjugate pair contributes one irreducible character
of the original degree, and a self-conjugate diagram contributes
two of half its degree. Thus the weights of the corresponding
families are multiplied by $1/2$ and $2^{1-\beta}$ respectively,
both bounded above and away from zero for $\beta\in K\cup\{0\}$.

\section{Distinct degrees near the maximum}
\label{sec:high}

Let $b_1(n)>b_2(n)>\cdots$ list the distinct character degrees
of $\mathfrak S_n$. For a strict partition $\lambda$ of $n$
with $r$ parts write
\[
 g_\lambda=\frac{n!}{\prod_i\lambda_i!}
      \prod_{i<j}\frac{\lambda_i-\lambda_j}{\lambda_i+\lambda_j},
 \qquad s_\lambda=2^{\lfloor(n-r)/2\rfloor}g_\lambda .
\]
These are the shifted standard tableau count and the spin degree,
respectively \cite[\S2.2]{BNOT}.

\begin{theorem}\label{th:high}
Let $A_n(R)$ count the distinct degrees satisfying
$\log b_1(n)-\log b_j(n)\le R$, and let $B_n(R)$ count all
characters in this range, including repetitions of a degree.
For any sequence $R=R(n)$ with
\[
   (\log n)^{-1}\le R\le\sqrt n,\qquad
        \frac{\log R}{\log n}\longrightarrow \gamma,
\]
one has
\[
   \log A_n(R)=n^{(1+\gamma)/3+o(1)},\qquad
   \log B_n(R)=n^{(1+\gamma)/3+o(1)}.
\]
More precisely, uniformly on $(\log n)^4\le R\le n^{1/2-\varepsilon}$
for each fixed $0<\varepsilon<1/2$,
\[
                  \log A_n(R)\asymp\log B_n(R)\asymp(nR)^{1/3}.
\]
The upper bound $\log B_n(R)\ll(nR)^{1/3}$ holds throughout
$n^{-1/12}\le R\le\sqrt n$.
The same assertions hold for $\mathfrak A_n$, and for the lists of
$g_\lambda$ and $s_\lambda$ on strict partitions, in each case
using the corresponding maximum. Counting both spin associates
where applicable gives the same asymptotic exponents.
\end{theorem}

In particular $b_j(n)/b_1(n)\to1$ uniformly for
$j\le\exp(n^{1/3-\varepsilon})$ for any fixed $\varepsilon>0$.
For $j\ge\exp(n^{1/3+\varepsilon})$ the ratio tends to zero
uniformly whenever such indices occur. The lower bound has to
separate degrees as well as diagrams. We first locate many
boundary steps where a unit exchange costs very little, then
choose a family whose effects on a second exchange can be
distinguished by divisibility.

There is also a distinction between the largest multiplicity
of any degree and the multiplicity of the largest degree.
Pak, Panova and Yeliussizov \cite[Remark~4.2]{PPY} conjectured
that the latter is bounded. As a first estimate, taking $R=n^{-1/12}$ gives
\[
 \#\{\lambda\vdash n:f^\lambda=b_1(n)\}
                 \le \exp(O(n^{11/36})).
\]
In particular the two multiplicities have different exponential
scales. We improve this estimate in
Section~\ref{sec:largest-atom}. The boundedness question remains open.

\subsection{The excess estimate for near-maximizers}

Take a diagram maximizing the quantity under study or within
logarithmic loss $R$ of the maximum.

Put $t=\sqrt n$ in the ordinary case. In the strict case set
$t=\sqrt{2n}$ and use the doubled diagram $\Lambda$ with
Frobenius coordinates
$(\lambda_1,\ldots,\lambda_r\mid\lambda_1-1,\ldots,\lambda_r-1)$.
Its positive occupied positions are exactly the parts of $\lambda$.
Its other sites satisfy $\eta_0=0$ and $\eta_{-i}=1-\eta_i$ for
$i>0$. By Bernstein, Henke and Regev \cite[Proposition~7.1]{BHR},
\[
              f^\Lambda=2^{-r}\binom{2n}{n}g_\lambda^2.
\]
In the ordinary case write $\Lambda=\lambda$.
Use $\rho_i$ as in Section~\ref{sec:primes} with the current $t$.
For an interval $[a,a+h)$ write $N_{a,h}$ and $u_{a,h}$ for
the sums of $\eta_i$ and $\rho_i$ over it. Set
\[
 c_h=-\log(1-h^{-2})\quad(h\ge2),\qquad
 U_j=\sum_{i<j}(\eta_i-\rho_i),
\]
\[
 \mathcal D=\sum_{2\le h\le Ct}c_h\sum_a
        (N_{a,h}-\lfloor u_{a,h}\rfloor)
        (N_{a,h}-\lfloor u_{a,h}\rfloor-1).
\]

Here $C$ is a sufficiently large fixed constant and $L=\log(2t)$.
The integer excess in the summand is nonnegative.

\subsection{Counting by successive bisections}

We show that the logarithm of the number of diagrams within log
loss $R$ is
\begin{equation}\label{eq:widthupper}
                  O((t^2R)^{1/3})\qquad (t^{-1/6}\le R\le t).
\end{equation}
For $R\ge t/2$ the ordinary partition bound suffices. Otherwise
put $K=R+L^4$. The side lengths of $\Lambda$ are $O(t)$,
$\|U\|_\infty\ll L+\sqrt{KL}$ and $\mathcal D\ll K$ by
\cite[Theorem~12.1 and its proof]{Vershik}. For $g_\lambda$ use
the weight there with $\beta=1$ and $z=(\log2)/2$, up to a
rank-dependent constant and a bounded parity correction. Include
the unweighted excess at distance one as well. It vanishes unless
$\rho_i=1$ and $\eta_i=0$, so the total added is
$2|U_{-\lceil2t\rceil}|\ll K$.

Place all possible nonzero heights in a fixed interval
$[1-T,T]$ of integer sites with $T\asymp t$ a power of two.
Choose the side bound and the cutoff in the excess estimate
large enough to cover this interval. Bisect repeatedly down to
single sites. For a block $I$ write $J_I$ for its sum of
unweighted pair excesses. On each level of block length $\ell$,
\begin{equation}\label{eq:treelevel}
                  \sum_{|I|=\ell}J_I\ll\ell^2 K
\end{equation}
since $c_h\ge h^{-2}$ for $h\ge2$.

The fractional parts of the heights are fixed by the reference
profile. Within a block order the sites by increasing fractional
part, breaking ties by decreasing site index. Write their integer
parts in this order as $z_1,\ldots,z_\ell$. The integer excess of
the pair in positions $i<j$ of this list is exactly
\[
                      (z_i-z_j)(z_i-z_j-1).
\]
Indeed for sites $a<b$ in spatial order,
$N_{a,b-a}-\lfloor u_{a,b-a}\rfloor=\lceil U_b-U_a\rceil$.
The tie convention puts $b$ first when the fractional parts agree.

Suppose the sum $Z_I=\sum_i z_i$ is known. Write $Z_I=q\ell+r_0$,
$0\le r_0<\ell$. Predict $z_i^*=q+1$ for $i\le r_0$ and $q$ otherwise.
If $z_i-z_i^*=u>0$ and $z_j-z_j^*=-v<0$, this pair contributes at
least $(u+v-1)(u+v)\ge2uv$ in either order. Thus
\begin{equation}\label{eq:prediction}
          J_I\ge 2\left(\sum_i(z_i-z_i^*)_+\right)^2,
\end{equation}
since the positive and negative discrepancies have equal total
magnitude. The sum of the integer parts in the left spatial half
therefore differs from its prediction by an integer $\delta_I$
with $2\delta_I^2\le J_I$. This one integer recovers both child
sums. Starting with the root sum we can recover the whole diagram.

Here is the counting estimate we will use twice. For any
collection of disjoint equal-length root blocks of total length $W$,
suppose that at each subsequent bisection the prediction errors
satisfy $\sum_{|I|=\ell}\delta_I^2\ll\ell^2 H$. The predictions
may depend on all sums already known. Given the root sums, the
logarithm of the number of completions is $O((W^2H)^{1/3})$.
Indeed at each level with $B=W/\ell$ blocks the integer errors
satisfy $\sum|\delta_I|\le\sum\delta_I^2\le A=C'\ell^2H$.
Their positive and negative parts give at most
$\binom{2B+\lfloor A\rfloor}{2B}$ choices, whose logarithm is
$O(\min(A,B)(1+|\log(A/B)|))$. At $\ell=(W/H)^{1/3}$ both
parameters have order $(W^2H)^{1/3}$. At distance $j$ dyadic
steps from this scale the cost is
$O((W^2H)^{1/3}(1+j)2^{-j})$. Summation proves the estimate.
With $W=2T$ and $H=K$ this already proves \eqref{eq:widthupper}
when $R\ge L^4$, since the root sum has polynomially many choices.

\subsection{A comparison of two diagrams at the same rank}

Suppose $t^{-1/6}\le R<L^4$. We replace the reference profile
by a second diagram in the same family. This will remove the
$L^4$ in the counting estimate. To repair rank after taking
midpoints we use the exchange estimate proved below, which
depends only on the excess and height bounds.

Take a dyadic length $M\asymp t^{2/5}$. Group the diagrams by the
sums $Z_I$ at this level and, for strict partitions, also by the
number of parts. Mark the blocks with $J_I>t^{3/10}$ and record
them completely. By \eqref{eq:treelevel} their total length is
$O(M^3 L^4/t^{3/10})=O(t^{9/10}L^4)$. Recording the sums and
marks costs $O(t^{3/5}L)$ bits. Applying the bisection estimate
to the marked blocks with $H\ll L^4$ costs $O(t^{3/5}L^4)$ more.
This is $o((t^2R)^{1/3})$ throughout the stated range.

Take any two diagrams $X,Y$ in one group. Denote their heights
by $U^X,U^Y$ and put $D_i=U_i^X-U_i^Y$. In each block of length
$M$ the number of sites with $D_i\ne0$ is $O(t^{3/20})$ by
\eqref{eq:prediction}, since both diagrams use the same prediction
and the marked blocks agree. We claim
\begin{equation}\label{eq:pairbudget}
 \sum_{i<j,\,j-i\ge2} c_{j-i}
 \left((D_i-D_j)^2-\mathbf1_{\{D_i-D_j\ \mathrm{odd}\}}\right)
 \ll R .
\end{equation}

At sites with $D_i$ odd choose $\epsilon_i=1$ to the left of
a cut and $-1$ to its right. Elsewhere put $\epsilon_i=0$.
In the strict case make this choice on positive sites and set
$\epsilon_{1-i}=\epsilon_i$, using $D_{1-i}=D_i$.
Choose the block containing a median odd site, on the positive
side in the strict case. Put the cut in its longest gap between
odd sites, allowing the two block boundaries as endpoints and
using the middle of the gap. If there are no odd sites take all
$\epsilon_i=0$. Each cut is at distance $\gg t^{1/4}$ from any
odd site, and $|\sum_i\epsilon_i|\ll t^{3/20}$. Form the two
height sequences
\[
            U^\pm=(U^X+U^Y\pm\epsilon)/2 .
\]
Their occupations are binary. Indeed adjacent odd sites have the
same sign, so the increment of the averaged particle count is
unchanged when integral, and otherwise rounds up or down from
$1/2$. Both diagrams have zero charge. The strict reflection and
the number of parts are preserved, using $D_1=0$ in that case.
Summing heights gives opposite rank errors $O(t^{3/20})$, since
the change of first moment equals minus the sum of height changes.

Only pairs of odd sites on opposite sides of a cut can have
$(\epsilon_i-\epsilon_j)^2$ greater than the parity term in
\eqref{eq:pairbudget}. Their total weight is
\begin{equation}\label{eq:cutcost}
       O\left(t^{3/10}\left(t^{-1/2}+L/M^2\right)\right)=o(R).
\end{equation}
Indeed among blocks touching a cut or adjacent to it use the
gap bound. For blocks at distance $kM$ up to a constant factor,
there are $O(k)$ pairs of blocks straddling the given cut for
each separation of $k\ge2$ blocks. Each such pair contributes
$O(t^{3/10}/(kM)^2)$. This also applies to the reflected cut.

For an ordinary or doubled diagram $Z$ put
$F(Z)=\log f^Z-\log(|Z|!)$. The change in the sum of $F$ for the
pair on passing to $U^+,U^-$ is exactly
\begin{equation}\label{eq:midpointgain}
 \frac14\sum_{i<j,\,j-i\ge2} c_{j-i}
       \left((D_i-D_j)^2-(\epsilon_i-\epsilon_j)^2\right).
\end{equation}
To verify this use a common finite cutoff in the Vandermonde
formula. The single-site terms cancel because the pairwise sum
of occupations at every site is unchanged. With $v(0)=0$,
$v(h)=\log |h|$ otherwise, the quadratic expression in a height
difference $d$ uses
\[
 \sum_{i<j}v(j-i)(d_{i+1}-d_i)(d_{j+1}-d_j)
       =-\tfrac12\sum_{i<j}c_{j-i}(d_i-d_j)^2.
\]
Here $c_h=2v(h)-v(h+1)-v(h-1)$, including $c_1=-\log2$,
and $\sum_{h\ge1}c_h=0$. The identity follows by expansion.
The sum over the two diagrams uses half this quadratic expression
in their difference, since their sum is fixed. Distance one
cancels because the two squared differences there are equal.

The new diagrams still satisfy $\|U^\pm\|_\infty\ll L^3$ and
$\mathcal D\ll L^4$ with the original reference. For the latter,
the change in the sum of the two integer excesses on any interval
with endpoints $i,j$ is
$((\epsilon_i-\epsilon_j)^2-(D_i-D_j)^2)/2$, so only
\eqref{eq:cutcost} can increase the total. Use the adjacent
exchanges below with $m=\lfloor t^{1/3}/L^2\rfloor$ in a fixed
positive bulk strip to correct the opposite rank errors. The
number of available moves of either sign on each diagram is
$\gg t/m$. The signs balance across the two diagrams, so the
common term in the single-move formula cancels. Moves in different
diagrams do not interact. The combined loss in $F$ is at most
$O(t^{3/20}L^3/m^2)=o(R)$, including the reflected moves in the
strict case. At the restored rank the sum of $F$ can exceed its
initial value by at most $2R$ in the ordinary case and $4R$
in the strict case by the doubled degree identity and the fixed
number of parts. Equations \eqref{eq:cutcost} and
\eqref{eq:midpointgain} prove \eqref{eq:pairbudget}.

Finally bisect the unmarked blocks. At each level group the
remaining possibilities by all sums already specified and use
one representative $X$ in each group to predict the left child
sums of any other member $Y$. On a parent block $I$ the integers
$D_i$ sum to zero. For $D_i=u>0$ and $D_j=-v<0$ the unweighted
term of \eqref{eq:pairbudget} is at least
$(u+v)^2-1\ge 2uv$. Such sites cannot be adjacent.
Thus the square of the prediction error is bounded by half the
sum of these unweighted terms on the block. The same representative
is used on the entire level. By \eqref{eq:pairbudget} the sum of
the squared errors is $O(\ell^2 R)$ there. The counting estimate
with $H\ll R$ now proves \eqref{eq:widthupper}.

\subsection{Adjacent moves with small loss}

For a site $i$ and a length $h$ let $B_{i,h}$ be the number
of particles in $[i-h,i)$ minus the number in $[i,i+h)$.
Define $b_{i,h}$ by the same rule with $\rho$ in place of
the occupations. Thus
\[
 B_{i,h}-b_{i,h}=2U_i-U_{i-h}-U_{i+h}.
\]
A right move takes a particle from $i-1$ to $i$ and has sign
$\sigma=1$. Its reverse is a left move of sign $-1$.
A positive integer cost in a block of length $m$ contributes
at least a constant times $m^{-2}$ to the energy. There are order
$t/m$ disjoint blocks, so most have zero cost when
$m^3\mathcal D/t$ is small. In each such block the heights fit
into a unit interval. We will find extrema within $O(1/m)$ of
its ends and show that moving at one costs only $O(1/m^2)$.

\begin{lemma}\label{lem:cheapsharp}
Suppose $\mathcal D\ll L^4$ and $\|U\|_\infty\ll L^3$,
where $L=\log(2t)$. Here $\|\cdot\|$ denotes distance to the
nearest integer. Fix $0<\alpha<\beta<2$.
For a sufficiently small constant $c>0$ and any integer
$m\to\infty$ with $m\le c(t/L^4)^{1/3}$, the following holds.
For each $\sigma\in\{1,-1\}$ there are $\gg t/m$ sites
$i\in[\alpha t,\beta t]$, separated by at least $m$, with
$(\eta_{i-1},\eta_i)=(1,0)$ for $\sigma=1$ and $(0,1)$ for
$\sigma=-1$, such that
\begin{equation}\label{eq:cheapsharp}
 \sum_{h\ge2}c_h\big(\sigma(B_{i,h}-b_{i,h})-1\big)
                 \ge -C/m^2 .
\end{equation}
\end{lemma}

\begin{proof}
Take a full grid of integer centers $s$ spaced $12m$ apart
with $I_s=[s-4m,s+4m]\cap\mathbb Z\subset[\alpha t,\beta t]$.
Write $D(x,y)$ for the integer cost of the pair $x,y$, taken
as zero at distance zero or one. At most $O(m^2 L^4)$ of
the $I_s$ contain any positive cost, since a positive cost
there contributes $\gg m^{-2}$ to $\mathcal D$. Choose $c$
so that this removes fewer than a quarter of the centers.
On each remaining $I_s$ the heights have range at most one.

Let $P(x)=\pi^{-1}\arccos(x/(2t))$, $V(x)=\int_0^x P(y)\,dy$
in the bulk, and $p=P(s)$. The heights modulo one are a
common translate of $-V$ modulo one. We also require
\begin{equation}\label{eq:cheapdio}
          \|kp\|\ge a m^{-1/4}k^{-3/4}
                           \qquad (1\le k\le2m)
\end{equation}
with $a>0$ a small fixed number. For any $0<w\le1$ the
number of centers with $\|kP(s)\|\le w$ is $O(wt/m+k)$,
since $|P'|\asymp1/t$ and the condition cuts out $O(k)$
intervals of total length $O(wt)$. Summing over $k$ shows
that the fraction lost is $O(a+m^3/t)$. We retain at least
half the centers for $a$ sufficiently small and $t$ large.

For a probability law $\nu$ on integer sites write $\Delta(\nu)$
for the supremum over circular intervals of the absolute
difference between the $\nu$-mass of the phases $U_x\bmod1$
in the interval and its length. Consider a law supported in
$[s-5J,s+5J]$, $m\le J\le c_0t$, where $c_0>0$ is sufficiently
small to stay in a fixed compact part of the bulk. Assume its
weights, extended by zero, satisfy
\[
  \|\nu\|_\infty\ll J^{-1},\qquad
  \|\nabla\nu\|_\infty\ll J^{-2},\qquad
  \|\nabla^2\nu\|_1\ll J^{-2},
\]
where $\nabla$ is the forward difference. We claim that
\begin{equation}\label{eq:cheapdis}
             \Delta(\nu)\ll 1/m+mJ/t.
\end{equation}

Split $\nu$ using the partition of unity
$\tau_r(x)=(1-|x-rm|/m)_+$, $r\in\mathbb Z$.
The weights $w_r=\nu\tau_r$ satisfy
$\|\nabla^2w_r\|_1\ll1/(mJ)$ by the product rule, since
$\|\nabla\tau_r\|_1=2$ and $\|\nabla^2\tau_r\|_1=4/m$.
There are $O(J/m)$ nonzero pieces. In each piece replace
$V(x)$ by $V(rm)+(x-rm)p$. This changes every phase by
$O(mJ/t)$, since $|P'|\ll1/t$ throughout the enlarged range.
It suffices to control the resulting probability measure on
the circle and then enlarge or shrink each test arc.
Twice summing by parts on each piece bounds the modulus of
the new measure's $k$-th Fourier coefficient by
$O((m\|kp\|)^{-2})$. For $K\le k<2K$ with $k\le m$, the
points $kp$ modulo one have mutual distances and distances
from zero at least $c_a m^{-1/4}K^{-3/4}$ by \eqref{eq:cheapdio}.
Ordering by distance from zero therefore gives
\[
 \sum_{\substack{K\le k<2K\\k\le m}}
     \frac1{k(m\|kp\|)^2}\ll_a K^{1/2}m^{-3/2}.
\]
Summing dyadically and applying the Erd\H os--Tur\'an
inequality with cutoff $m$ proves \eqref{eq:cheapdis}.

Apply \eqref{eq:cheapdis} with $J=m$ to the probability weights
$\xi(x)=m^{-1}(1-|x-s|/m)_+$, and put $\mu_s=\xi(U)$.
The maximum of $\sigma U$ on $[s-m,s+m]$ and its maximum
on $I_s$ both differ from $\sigma\mu_s+1/2$ by $O(1/m)$.
Indeed a unit interval ending at either maximum contains all
central heights. Integrate their distribution function
on that interval, using open and closed arcs to sandwich
the contributions of phases tied at its two endpoints.
Thus at a central maximum $i$ we have
\begin{equation}\label{eq:cheappeaksharp}
 2\sigma(U_i-\mu_s)\ge1-O(1/m),\qquad
 \sigma(U_i-U_{i\pm h})\ge-O(1/m)\quad (1\le h\le2m).
\end{equation}
For $h=1$ these inequalities imply the required occupations
since $\rho$ stays away from zero and one.

For $h\le2m$ both reference counts are $hp+O(m^2/t)$.
Unless $\|hp\|\le C/m$, integrality and
\eqref{eq:cheappeaksharp} give $\sigma B_{i,h}\ge1$.
At a positive peak, for example, the left count is at least
$\lceil hp\rceil$ and the right count at most $\lfloor hp\rfloor$.
Even at exceptional lengths $\sigma B_{i,h}\ge-1$.
By \eqref{eq:cheapdio} each exceptional length is $\gg m$
and there are only $O(1)$ of them by the same spacing bound.
Since $|b_{i,h}|\ll h^2/t$, the sum of all negative parts
through length $2m$, with weights $c_h$ for $h\ge2$, is
$O(m^{-2}+m/t)=O(m^{-2})$.

For the tail take a smooth nondecreasing function $\chi$
equal to zero on $(-\infty,1]$ and one on $[2,\infty)$.
With $\phi(x)=\chi(x)-\chi(x/2)$, write
$\chi(h/m)=\sum_J\phi(h/J)$ over $J=m,2m,4m,\ldots$.
The complementary weight is covered by the preceding estimate.
For $J\le c_0t$ let $\nu$ be either of the laws on $i\pm h$
with weights proportional to $c_h\phi(h/J)$. The normalizing
sum is $\asymp 1/J$ and the weights satisfy the hypotheses
of \eqref{eq:cheapdis}, since $\phi$ is supported on $[1,4]$
and the derivatives of order $r\le2$ of $-\log(1-x^{-2})$
there at scale $J$ are $O_r(J^{-2-r})$.
Let $\omega=(\xi+\nu)/2$. We use
\begin{equation}\label{eq:cheapmeanssharp}
 |\nu(U)-\mu_s|
 \ll \Delta(\xi)+\Delta(\nu)+
       \left(\sum_{x,y}\omega(x)\omega(y)D(x,y)\right)^{1/2}.
\end{equation}
To see this, denote the sum under the square root by $e$.
For $e\ge1/64$ the pairwise bound
$|U_x-U_y|\le1+\sqrt{D(x,y)}$ suffices. Otherwise the
$2\sqrt e$ and $1-2\sqrt e$ quantiles under $\omega$ are
at distance at most one, since two independent heights differ
by more than one with probability at most $e$. For $e=0$
choose a unit interval containing the entire range. Reduce the heights into a common unit
interval containing these quantiles. On the exceptional set
of mass $O(\sqrt e)$ the change is at most
$2+\sqrt{D(x,y)}$ for any $y$ inside the interval. Averaging
and applying Cauchy--Schwarz bounds the change of either mean
by $O(\sqrt e)$, since both laws are dominated by $2\omega$.
The reduced means differ from the midpoint by at most the
respective discrepancies, with endpoint ties again covered
by one-sided limits. This proves \eqref{eq:cheapmeanssharp}.

Set $C_s=[s-m,s+m]\cap\mathbb Z$ and
$K_{s,J}=[s-5J,s+5J]\cap\mathbb Z$.
In \eqref{eq:cheapmeanssharp} the central cost vanishes and
the other terms of $e$ are bounded by a constant times
\[
 \frac1{mJ}\sum_{x\in C_s,\ y\in K_{s,J}}D(x,y)
  +\frac1{J^2}\sum_{x,y\in K_{s,J}}D(x,y).
\]
The first sum counts a given pair for at most one center
and the second for $O(J/m)$ centers. Since
$\sum_{0<|x-y|\le10J}D(x,y)\ll J^2\mathcal D$
for $c_0$ small enough, the average over retained centers
is $O(JL^4/t)$ for each term.

By \eqref{eq:cheappeaksharp}, the negative part of the sum
on this band is bounded by $O(1/J)$ times the sum of $1/m$
and the two absolute mean differences. Its average is thus
\[
  O\left(\frac1J\left(\frac1m+\frac{mJ}t+
                    L^2\sqrt{J/t}\right)\right).
\]
Summing gives $O(m^{-2}+mL/t+L^2/\sqrt{mt})=O(m^{-2})$
by $m^3L^4\ll t$. Larger bands cost $O(L^3/t)$ in total
by the height bound. Markov's inequality leaves a positive
proportion of centers for either sign, and their selected
sites have the required separation.
\end{proof}

\subsection{The degree cost of balanced exchanges}
We use the notation of Lemma~\ref{lem:cheapsharp}, continuing $P$
by one to the left and zero to the right outside the bulk.
The starting diagrams are either maximizers or the two
intermediate diagrams in the proof of \eqref{eq:pairbudget}.
Keep the reference $t$ fixed throughout the exchanges, even when
the intermediate ranks vary. In the strict case a move at a positive
index $i$ is repeated, with the same sign, at $1-i$. For
$h<i$ the actual differences $B_{1-i,h}$ and $B_{i,h}$ agree
by reversal and complementation. For larger $h$ the discrepancy
between them is at most one, due to the zero site. For the
reference we have $b_{-i,h}=b_{i,h}$, with a shift by one
costing $O(\min(h/t,1))$ in the compact bulk for $h$ up to a
small fixed multiple of $t$ and $O(1)$ thereafter.
Thus \eqref{eq:cheapsharp} also holds at the reflected site, at
additional cost $O(L/t)$.

Consider first a single move. After removing the common rank
factorial, the logarithm of its ratio in the ordinary
Vandermonde formula, truncated to the first $R$ particles,
is
\[
  \sigma(1-\log R)+
      \sum_{h=2}^R c_h(\sigma B_{i,h}-1)+o(1)
                  \qquad (R\to\infty).
\]
Indeed for a right move the particle factorial contributes
$-\log(R+i)$, and sites $i-1-r$ and $i+r$, $r\ge1$, give
opposite coefficients $\log(1+1/r)$ when occupied.
Use $\sum_{h>r} c_h=\log(1+1/r)$ for $r\ge1$.
The terms $-1$ remove the two sites of the move. With
truncated counts the sum extends over all $h\ge2$. For
$h>R+O(t)$ the truncated count difference equals $R$ for
large $R$ at fixed $t$, and $R\sum_{h>R}c_h\to1$.
Truncation affects at most $O(t)$ intervening lengths,
with total error $o(1)$. The left move gives the same
formula with $\sigma=-1$.

For any two indices $i,i'$ in a fixed compact part of the bulk,
\[
              \sum_{h\ge2} c_h(b_{i,h}-b_{i',h})=O(L/t).
\]
Indeed let $D_i(x)=P(i-x)-P(i+x)$, so
$b_{i,h}=\int_0^h D_i(x)\,dx$. The sum equals
\[
      \int_0^\infty(D_i(x)-D_{i'}(x))\,\frac{dx}{x}
                  +O(L/t).
\]
This follows from $\sum_{h>x,\,h\ge2} c_h=x^{-1}+O(x^{-2})$
for $x\ge1$, since $D_i(x)=O(\min(x/t,1))$.
The integral vanishes. Indeed $D_i(x)$ is the mass of
$[i-x,i+x]$ under the arcsine law on $[-2t,2t]$, so integration
to a common cutoff larger than $4t$ gives the difference
of two equal logarithmic potentials. The potential is constant
on the interval by writing the integration variable as
$2t\cos\theta$ and using the cosine difference identity, which
combines the two log-sine integrals into an integral over a full
period.

For any balanced set of $k$ moves from Lemma~\ref{lem:cheapsharp}
with all move indices mutually at distance at least $m$ and the
same number of moves of either sign, the common terms cancel.
We take the indices in a fixed compact subinterval of the
positive bulk after division by $t$. Each pair of moves at distance $s$
introduces a further error $O(s^{-2})$ in the logarithm
by a second difference of $\log s$. The sum of these errors is
$O(k/m^2)$ by spacing. In the strict case apply the same
conclusion to both the moves and their reflections and divide
the log ratio by two, since the number of parts is fixed.
Consequently the total log loss in each case is at most
\begin{equation}\label{eq:bulk-loss}
                         Ck/m^2 .
\end{equation}
For the two intermediate diagrams this upper bound applies to
their combined loss in $F$ whenever the moves balance across
both diagrams. Spacing is needed only within each diagram.
For doubled diagrams use the estimate for $F$ before dividing by two.

\subsection{Choosing prime divisors for a mixed ratio}
Fix $0<\delta<1$ and suppose
$1/\log n\le R\le t^{1-\delta}$. Define
\[
 R_0=\max(L^4,R),\qquad
 m=\lfloor c_2(t/R_0)^{1/3}\rfloor,\qquad N=t/m.
\]
Here $c_2>0$ is a sufficiently small fixed constant, so that
Lemma~\ref{lem:cheapsharp} applies. Thus $N\asymp(t^2 R_0)^{1/3}$.
Start at a maximizer and take four disjoint closed subintervals
of $(1/4,3/2)$ of positive length in increasing order, dilated
by $t$. Use the lemma with scale $m$ on the first two strips.
Take a set $A$ of $\asymp N$ right moves in the first and the
same number of left moves in the second. Use the lemma at scale
$\lceil L\rceil$ to obtain a set $B$ of $\asymp t/L$ right moves
in the third strip and a left move at $d$ in the fourth. Each
choice $b\in B$ gives an additional balanced pair of moves $V$
at $b,d$. It costs $O(L^{-2})$ in the logarithm, which is $o(R)$.
For strict diagrams repeat each move at its reflection.
Our congruences involve only the positive indices.

Choose $\nu>0$ sufficiently small that $N\le t^{1-6\nu}$ for
large $t$. We will ensure that for a single $b\in B$ there
are $\gg_\delta N$ different $a\in A$ with distinct primes
$p\in[Nt^\nu,Nt^{2\nu}]$ dividing $b-a$.

For a prime $p\in[P,2P]$ and residue $u$ let $A_{p,u}$ count the
members of $A$ in this residue, and use the same notation for $B$.
We use the elementary large sieve estimate
\begin{equation}\label{eq:sieve}
 \sum_{P\le p\le2P}\sum_{u\bmod p}
           (A_{p,u}-|A|/p)^2
      \ll (P^2+t)|A|/P,
\end{equation}
where sums over $p$ run over primes.
Translate the set into $[0,2t]$ and put
$V(\theta)=\sum_{a\in A}\exp(2\pi i a\theta)$ for this translate.
By finite Fourier orthogonality the left side is at most $1/P$
times the sum of $|V(h/p)|^2$ over $1\le h<p$ and the indicated
primes. These fractions on the circle are separated by at least
$1/(4P^2)$. Bound each point value of $|V|^2$ by its average on
a centered interval of length $1/(5P^2)$ plus the integral of the
absolute derivative there. The intervals are disjoint and
$\int |(|V|^2)'|\le2\|V\|_2\|V'\|_2\ll t|A|$ by Parseval.
This proves \eqref{eq:sieve}.

For primes in our range the total incidence count is
\[
 \sum_{p,u} A_{p,u} B_{p,u}
  =|A||B|\sum_p 1/p+O\left(Nt^{2\nu}\sqrt{|A||B|}\right)
  \gg_\delta |A||B|.
\]
Indeed apply Cauchy--Schwarz to the two centered residue counts
in each dyadic range $[P,2P)$, using \eqref{eq:sieve} and
$P^2\ge t$, and sum the resulting geometric progression.
The ratio of the error to $|A||B|$ is $O(t^{-\nu}\sqrt L)$.
The reciprocal sum is bounded below by a positive constant
depending on $\delta$ by partial summation and the prime number
theorem.

For a given $b$, each $a$ contributes at most one such prime,
since $(Nt^\nu)^2>2t$. We must also prevent two different
$a,a'$ from using the same prime. For each such collision the
prime divides $a-a'$, so it is specified by the pair, and
$O(t/(Nt^\nu))$ possible $b$ lie in this residue class. Thus
the number of collisions is $O(Nt^{1-\nu})=o(|A||B|)$.
Deleting repetitions and averaging over $B$ gives the desired
$b$ and matches. Keep a sufficiently small fixed fraction
of these matches, so that fewer than half the compensating
moves on the second strip will be used.

For each selected $a$ choose a left move at $c$ in the second
strip and write $U$ for this combination. These compensating
moves will be chosen distinct. Write $f$ for the function being
maximized, and consider
\[
            \mathcal R(U)=\frac{f(U,V)f(\varnothing)}{f(U)f(V)}.
\]
For $U$ put $\mathcal U=\{a-1,a,c-1,c\}$ and write
$\epsilon_u=-1$ at old and $+1$ at new positions.
Use the same convention for $\mathcal V=\{b-1,b,d-1,d\}$.
By the ordinary and strict product formulas,
\begin{equation}\label{eq:mixed}
   \mathcal R(U)=\prod_{u\in\mathcal U,\,v\in\mathcal V}
         \left(\frac{v-u}{(v+u)^\tau}\right)^{\epsilon_u\epsilon_v},
 \qquad
 \tau=\begin{cases}0&\text{ordinary},\\1&\text{strict}.\end{cases}
\end{equation}

In this formula $(b-a)$ occurs twice with exponent $+1$,
once for the two old sites and once for the two new ones.
Modulo $p$, replacing $a$ by $b$ in the other factors involving
$a-1,a$ gives a fixed list of nonzero integers of size $O(t)$.
Discard the $O(1)$ primes in our range dividing any of them.
For $c$ and $c-1$ we need only avoid a fixed number of residues
modulo $p$. This excludes $O(1+t/(Nt^\nu))=o(N)$ sites per prime.
Hence the compensating sites can be chosen successively.
The assigned prime now has valuation two in $\mathcal R(U)$.

From a pair of moves draw an arrow to each other pair whose
prime divides any of its factors in \eqref{eq:mixed}. The
outdegree is bounded by an absolute constant since there are
at most 32 integers, all of size $O(t)$. Every induced subgraph
therefore has a vertex of bounded degree in the underlying
undirected graph. Repeatedly selecting such a vertex and removing
it and its neighbors gives an independent family of size
$M\gg_\delta N$. The products of the corresponding $\mathcal R(U)$ over
different subsets are distinct by the private valuations.

\subsection{The number of distinct values}
Take
\[
                  k=\lfloor c R m^2\rfloor
\]
with $c>0$ sufficiently small in terms of $\delta$.
Then $k\to\infty$ and $k\le M/2$.
For any $k$-subset $\mathcal S$ of the independent family,
the values $f(\mathcal S)$ and $f(\mathcal S,V)$ are both
within log loss $R$ of the maximum by \eqref{eq:bulk-loss},
since the cost of $V$ is $o(R)$ and the interactions of $V$ with
the chosen pairs contribute $O(k/t^2)$ by separation.
Their ordered pair determines
\[
  \frac{f(\mathcal S,V)f(\varnothing)}
             {f(\mathcal S)f(V)}
                 =\prod_{U\in\mathcal S} \mathcal R(U),
\]
because all interactions in the product formulas involve at
most two sites. Thus there are at least $\binom{M}k^{1/2}$
distinct values.

In the ordinary case all the positive moves leave the negative
sites fixed. At most one resulting diagram is self-conjugate,
since this requires $\eta_i=1-\eta_{-1-i}$ on all sites.
Each other diagram gives an irreducible character of
$\mathfrak A_n$ of the same degree, and the alternating maximum
is at most the ordinary one. Hence we lose at most one distinct
value.

Since $k\asymp (R/R_0)N$ and $k\le M/2$ for $c$ small,
the binomial bound proves, uniformly for $1/\log n\le R\le t^{1-\delta}$,
\begin{equation}\label{eq:sharpbin}
 \log A_n(R)\gg_\delta (t^2R_0)^{1/3}
                         \frac R{R_0}\log\frac{eR_0}R .
\end{equation}
For $R\ge L^4$ this matches \eqref{eq:widthupper} up to
constant factors. For smaller $R$ the exponents still coincide.
For $\gamma=1/2$ apply monotonicity with $R=n^{1/2-\varepsilon}$
for each fixed $0<\varepsilon<1/2$ and use the partition bound
from above.

For the alternating upper bound, apply just one balanced pair
at scale $\lfloor c_2(t/L^4)^{1/3}\rfloor$ to an ordinary
maximizer. Either this diagram or the original one fails to be
self-conjugate. Hence the log maxima differ by $O(L^{8/3}t^{-2/3})$.
Every alternating degree arises from an ordinary degree at least
as large, and each ordinary character contributes at most two
constituents. Thus \eqref{eq:widthupper} also holds for alternating
groups, by increasing $R$ to $2R$ for small $R$ and using the
partition bound for large $R$. This proves Theorem~\ref{th:high}.

Taking $R=1/\log n$ proves the uniform ratio assertion and
thus \cite[Conjecture~4.2]{Craven}. For the other direction take
$R=n^\varepsilon$ with $0<\varepsilon<1/2$ and use monotonicity
for larger $\varepsilon$. Substitution for $j\le4$ gives all
four inequalities of \cite[Conjecture~4.1]{Craven} for
sufficiently large $n$.

\subsection{A rate for polynomially many top degrees}
A shorter prime interval allows both pairs of moves to have
cost $O(L^{8/3}t^{-2/3})$. Use the same four strips, all with
$m=\lfloor c_2(t/L^4)^{1/3}\rfloor$, and take
$|A|\asymp|B|\asymp t/m$. Put $P=t^{2/3}$. By \eqref{eq:sieve},
\[
  \sum_{P\le p\le2P}\sum_{u\bmod p}
           (A_{p,u}-|A|/p)^2
       \ll P|A|=o(|A||B|/L).
\]
The estimate for $B$ gives $\sum B_{p,u}^2\ll |B|^2/L$
using $\sum_{P\le p\le 2P}1/p\asymp1/L$.
Cauchy--Schwarz therefore yields
\[
 \sum_{b\in B}\sum_{P\le p\le2P}
    |A_{p,b\bmod p}-|A|/p|=o(|A||B|/L).
\]
For some $b\in B$ all but $o(P/L)$ primes in this range
have a match in $A$, and the matching sites are distinct.
The same argument with compensators and private valuations
leaves $M\gg P/L$ independent pairs. For any fixed positive
integer $k$ the bound $\binom Mk^{1/2}$ now counts values
within log loss $O_k(L^{8/3}t^{-2/3})$. Taking $k>6D$ gives
for every fixed $D>0$
\[
       1-\frac{b_{\lfloor n^D\rfloor}(n)}{b_1(n)}
              \ll_D n^{-1/3}(\log n)^{8/3}.
\]
This also holds for the other three lists.

\subsection{Prime exponents for strict partitions}

\begin{corollary}\label{cor:spinatom}
Let $t=\sqrt{2n}$ and $F_\lambda=g_\lambda$ or $s_\lambda$.
On strict partitions of $n$ give $\lambda$ weight proportional
to $F_\lambda^\beta$. With $\mathcal P,N,Q$ as in
Theorem~\ref{th:valuations} for this $t$, every atom of
$(\nu_p(F_\lambda)\bmod Q)_{p\in\mathcal P}$ has probability
at most $e^{-ct}$, uniformly for $\beta\in K\cup\{0\}$.
\end{corollary}

\begin{proof}
Use the parts as occupied positive sites. For $\beta=0$ take
independent bits of means $(1+\exp(ai/t))^{-1}$ at $i\ge1$,
where $a=\pi/\sqrt6$. Conditioning on total position $n$ gives
the uniform law. The logarithm of the conditioning probability
is $o(t)$, since the number of strict partitions is
$\exp(at+o(t))$ by the distinct-parts asymptotic \cite{HR} and
$\sum_{i\ge1}\log(1+e^{-ai/t})=at/2+o(t)$.
For $\beta\in K$ the doubled diagram has
$I=\log((2n)!/(f^\Lambda)^2)=O_K(t)$ except
with probability $e^{-\Omega_K(t)}$.
Indeed \cite[Theorem~12.1]{Vershik} supplies a trial diagram with
$I=O(t)$, and
$\log F_\lambda=C_{n,F}-I/4+O(t)$ uniformly, with
$C_{n,s}=\tfrac12\log(n!)$ and $C_{n,g}=C_{n,s}-\tfrac n2\log2$.
There are at most $e^{O(t)}$ choices. The same side bound as in
Section~\ref{sec:primes} and \cite[Proposition~3.1]{Nwa} give
\[
         \sum_{h\ge2}c_h\sum_a(U_{a+h}-U_a)^2=O_K(t).
\]

Use left starts in $M\mathbb Z\cap[0.25t,0.27t]$ and right
starts in $(r+3+M\mathbb Z)\cap[1.24t,1.48t]$ for primes in a
common residue class $r$ modulo $M$. The block argument of
Lemma~\ref{lem:matched} applies unchanged to these positive
sites. Replacements preserve the number and sum of parts.
Their logarithmic cost is $O_M(1)$ by the strict product formula.
Indeed the constant and linear terms cancel in $\log(x!)$ by
Stirling's formula on these strips, and in $\log(x+z)$ or
$\log|x-z|$ for an exterior part $z$ the remainder is bounded
by $O_M((1+\operatorname{dist}(z,\text{block}))^{-2})$,
using a constant bound for the nearby differences.
The same estimate for four-site exchanges bounds mixed
interactions at distance $d$ by $O(d^{-2})$.

Sums of two moving sites divided by $t$ lie, up to $O(1/t)$,
in $[0.50,0.54]$, $[1.49,1.75]$ or $[2.48,2.96]$.
None can be a multiple of any $p\in[t,6t/5]$, since
$2p\le2.4t$ and $3p\ge3t$. Thus only differences contribute
mixed terms to the prime exponents, giving exactly the same
shifted products as in Theorem~\ref{th:valuations}. The edge
selection and Theorem~\ref{th:shifted} give the asserted bound.
\end{proof}

\subsection{A quasipolynomial bound at the largest degree}
\label{sec:largest-atom}

We now count all labels, including repetitions, in windows that
may shrink to a single point. The distinction between the largest
multiplicity and the multiplicity of the largest degree is particularly
marked here.

\begin{theorem}\label{th:largest-atom}
Let $B_n(R)$ be as in Theorem~\ref{th:high}, for the symmetric
or alternating group, shifted tableaux or spin degrees. Uniformly for
$0\le R\le(\log n)^4$,
\begin{equation}\label{eq:atom}
 \log B_n(R)\ll(\log n)^{8}+(nR)^{1/3}(\log n)^2.
\end{equation}
In particular the multiplicity of the largest irreducible
character degree of $\mathfrak S_n$ is at most
$\exp(O((\log n)^{8}))$.
\end{theorem}

The proof uses two facts about rounding a pair of diagrams.
On a whole interval we can round every half-integer up in one
diagram and down in the other. This saves energy if the height
difference has both signs. It may change the two ranks. We can
balance the rank changes on all but logarithmically many intervals
by equal subset sums. Recording those exceptional intervals in full
would be expensive. Instead we subdivide only their neighborhoods.
A choice of cuts with small local mass at every scale keeps the total
loss small over all the subdivisions.

\begin{proof}
Use $t,L,U_i,J_I$ from the proof of Theorem~\ref{th:high}.
The sites under consideration form an interval of length $O(t)$,
padded when needed by sites on which all height differences vanish.
In the strict case use only the positive sites and first record the
number of parts. For two members $X,Y$ write $D_i=U_i^X-U_i^Y$.
In the doubled diagram $D_{1-i}=D_i$ and $D_0=D_1=0$. In the
ordinary case use the full interval. These differences are integral,
and $|D_{i+1}-D_i|\le1$. All heights are $O(L^3)$. In this proof
a record of a height or of a sum of heights costs $O(L)$ in the
logarithm of the number of choices, since their fractional parts
are fixed.

For the alternating group first separate the self-conjugate labels.
Their ordinary degrees are twice their constituent degrees, hence
within log loss $R$ of the ordinary maximum. For every other label
record a pair of sites $i,-1-i$ witnessing failure of conjugation
symmetry, with their occupations. Such a pair has equal occupations,
since conjugation sends $\eta_i$ to $1-\eta_{-1-i}$. There are
$O(t)$ choices. All midpoints used below preserve every occupation
on which the two inputs agree, so the new diagrams stay
non-self-conjugate. Their ordinary degrees are thus at most the
alternating maximum. The original ordinary loss is at most
$R+\log 2$, sufficient for the same estimates on heights, support
and excess. The number of associates or constituents introduces
at most a constant factor.

In all cases we have the following two estimates.
First, on disjoint blocks $I$ of length $M$ whose height sums
have been recorded, put $s_I=\sum_{i\in I}|D_i|$. Then
\begin{equation}\label{eq:atom-budget}
 \sum_I s_I^2\ll \sum_I (J_I(X)+J_I(Y))\ll M^2 L^4 .
\end{equation}
The first inequality follows from \eqref{eq:prediction} since
the two predictions are identical. The second follows from
$c_h\ge h^{-2}$ and the distance-one estimate, as in
\eqref{eq:treelevel}. The same holds with shortened end blocks
and deterministic padding, since predictions may be made on
the unpadded intervals. Second, whenever
$(U^X+U^Y\pm e)/2$ are legal diagrams of the original ranks,
preserving the number of parts in the strict case and the
recorded occupations when required, \eqref{eq:midpointgain} gives
\begin{equation}\label{eq:atom-gain}
 \sum_{\substack{i<i'\\i'-i\ge2}} c_{i'-i}
       \left((D_i-D_{i'})^2-(e_i-e_{i'})^2\right)\le16R .
\end{equation}
Indeed the gain of the two ordinary log degrees is at most $2R$,
or $4R$ on the doubled diagrams. Here and below the sum in
\eqref{eq:atom-gain} uses both halves in the doubled case.

\paragraph{A metric and a refinement.}
Choose a dyadic integer $M_0$ comparable to
$\min(t,(t/R)^{1/3})$, taking $M_0\asymp t$ when $R=0$.
Set $K=\lceil C_0 L^4\rceil$ with a sufficiently large absolute
$C_0$. Partition the sites into consecutive cells $Q$ of length
$K M_0$, padding at the end. Their number is
$P\ll1+t/(KM_0)$. Use the metric
\[
 d(X,Y)=\left(\sum_Q\left(\sum_{i\in Q}|D_i|\right)^2\right)^{1/2}.
\]
For a class of diameter at most $S$ we will obtain subclasses of
diameter at most
\begin{equation}\label{eq:atom-contract}
               S/2+C\sqrt{KL}\,M_0\sqrt R
\end{equation}
at logarithmic cost $O((t/M_0)L+KL^3)$.
We may assume $t$ sufficiently large throughout.

The refinement uses lengths $M=M_0,M_0/2,\ldots,1$. Initially
all sites are active. Subsequently the active set is a union
of $O(L)$ intervals, each of length at most $4KM$ at the
current scale. At $M=1$ simply record all active heights. At
$M>1$ subdivide each $Q$ into cells $J$ of length $H=KM$
and each $J$ into blocks $I$ of length $M$. For each cell
meeting the active set mark it and its immediate neighbors.
The number of marked cells is $O(P)$ at the first level and
$O(L)$ at each subsequent level. Record the block sums on the
marked cells and the two adjacent cells on either side.
In each resulting class choose a common reference $X_0$.

\paragraph{Cuts with small local mass.}
For a member $Y$ put $a_i=|U_i^Y-U_i^{X_0}|$. Write $J^+$ for
$J$ together with its two neighbors on either side, truncated
at the ends, and $b_J=\sum_{i\in J^+}a_i$. For each marked cell
choose an integer cut $c_J$ in its middle half such that for
every integer $h\ge0$,
\begin{equation}\label{eq:atom-cut}
 \sum_{i\in J^+,\,|i-c_J|\le h} a_i
        \le 20(2h+1)b_J/H .
\end{equation}
Indeed if $b_J=0$ there is no restriction. Otherwise choose
one violating interval for each bad center and greedily retain
disjoint intervals in decreasing order of length. Their lengths
sum to at most $H/20$, since their masses on $J^+$ sum to at most
$b_J$. Tripling the retained intervals covers every bad center,
leaving a permissible cut in the middle half.
By \eqref{eq:atom-budget} and Cauchy--Schwarz on at most $5K$
blocks, $b_J\ll\sqrt K ML^2$. Thus $20b_J/H<1$ by the choice
of $C_0$. At $h=0$ we get $a_{c_J}=0$ by integrality.
At the two outer endpoints use fixed cuts in the
padding where the differences vanish. In the strict case the
left endpoint is site $1$, where $D_1=0$.

The selected intervals are the two half-open intervals incident
to the cut of each cell meeting the active set. Their other ends
are the cuts in the neighboring cells, or the fixed end cuts
if a neighbor is absent. Count a common interval just once. They cover that set
and each has length at most $2H$. Record the cut locations and
the sum of heights on each selected interval. Thus two members
with the same records have $D_{c_J}=0$ and zero sum of $D$ on
each selected interval.

For such a pair sum first over the working interval only, hence
over positive sites in the strict case. The total interaction
across the selected boundaries satisfies
\begin{equation}\label{eq:atom-cross}
 \sum_{\substack{i<i',\ i'-i\ge2\\
          \text{some selected boundary separates }i,i'}}
           c_{i'-i}|D_iD_{i'}|\ll L S^2/H^2 .
\end{equation}
To verify this, the sum of squared cell masses of $a$ is at most
$S^2$, because the cells refine the $Q$ and the masses are
nonnegative. Hence $\sum_J b_J^2\le25S^2$. For sites in the same
or adjacent cells separated by a selected cut $c_J$, group
the distances into $h\le i'-i<2h$ for dyadic $2\le h\le 2H$.
Both endpoints lie in $J^+$ and within $2h$ of the cut.
By \eqref{eq:atom-cut} their total interaction on this scale is
at most
\[
  C h^{-2}\left(\frac{h}{H}(b_J(X)+b_J(Y))\right)^2 .
\]
Here $b_J(X)$ and $b_J(Y)$ use the same reference $X_0$.
There are $O(L)$ scales since $\log H=O(L)$.
For cells $k\ge2$ apart use $O((kH)^{-2})$, sum the products
of cell masses by Cauchy--Schwarz, and sum $k^{-2}$.
In the doubled case assign a selected interval and its reflection
to the same group. For interactions of distinct groups on opposite
sides, the reflected distance $i+i'-1$ of two positive sites is
at least $|i-i'|$. Project to the positive side and use the
same estimates. Projected neighbors separated by a cut have a
zero factor. This proves \eqref{eq:atom-cross} for the interactions
needed in \eqref{eq:atom-gain}. A block split by $c_J$ has mass at most
$CM(b_J(X)+b_J(Y))/H$ by \eqref{eq:atom-cut}, whence
\begin{equation}\label{eq:atom-split}
              \sum_{I\text{ split}}s_I^2\ll S^2/K^2 .
\end{equation}

\paragraph{Rounding at fixed rank.}
Give each selected interval a weight equal to its number of
odd $D_i$. If two different subsets of the intervals have equal
total weight, remove their intersection and give their two
differences signs $+1$ and $-1$, respectively. Set those intervals
aside and repeat with the rest. This also signs any interval of
weight zero. At termination the unsigned intervals have distinct
subset sums. There are $O(L)$ of them since the weights have
total $O(t)$.

On each signed interval put $e_i$ equal to its sign at odd sites
and zero elsewhere. On the remaining sites put $e_i=D_i$.
Reflect the assignment in the strict case. The proposed new
heights $(U^X+U^Y\pm e)/2$ are legal. Indeed on each signed
interval the cumulative particle counts are the consistent upper
and lower roundings of the average counts. They have binary
increments and agree at the cuts, where $D$ vanishes. An integral
increment of the average survives either rounding. Thus any
occupation shared by the two members is preserved. The signed
intervals each have zero sum of $D$, and their total sum of $e$
is zero by the choice of signs. Both ranks are therefore unchanged.
In the strict case reflection and the common number of parts are
preserved as well.

Within any signed interval, including its reflected copy when
applicable, every summand of \eqref{eq:atom-gain} is nonnegative.
It vanishes on pairs of unchanged sites. Elsewhere its negative
part costs at most $4c_{i'-i}|D_iD_{i'}|$ because $|e_i|\le|D_i|$.
On a whole block $I$ in a signed interval the positive and negative
parts of $D$ have equal mass $s_I/2$. Every pair of opposite signs
is at distance at least two. On such a pair the difference of
squares is at least $2|D_iD_{i'}|$. Summing with
$c_{i'-i}\ge M^{-2}$ and using \eqref{eq:atom-cross} gives
\[
 \sum_{I\text{ wholly signed}}s_I^2
           \ll M^2R+ L S^2/K^2 .
\]
Together with \eqref{eq:atom-split} this controls all sites of
the signed intervals. Each original $Q$ meets at most $O(KL)$
contributing blocks: at the first level it has just $K$,
and thereafter only $O(L)$ cells are marked in total. Thus
the metric restricted to the signed intervals is bounded by
\begin{equation}\label{eq:atom-onelevel}
 C\sqrt{KL}\,(M\sqrt R+ \sqrt L\, S/K).
\end{equation}

\paragraph{Iteration.}
The assignment of signs used a pair. To refine an entire class
with common records, fix one representative and compare each
member with it. Record the list of remaining unsigned selected
intervals, at cost $O(L^2)$, and declare their union the next
active set. In each subclass this union is common. The signed
intervals as a set are also common, so \eqref{eq:atom-onelevel}
applies there to any two members at twice the cost by the
triangle inequality. The new active intervals can extend past
the previous active set. This is harmless since the previous
active set is covered by the signed intervals and the new active
set. There are $O(L)$ new intervals of length at most $2KM$,
which is $4K$ times the next block length.

Continue to $M=1$. All sites are covered by the signed sets
from the successive stages and the last recorded set. Sum
\eqref{eq:atom-onelevel} by the triangle inequality, using
$\sum M\le 2M_0$ and $O(L)$ levels. The diameter is at most
\[
 C\sqrt{KL}\,M_0\sqrt R+C L^2 S/\sqrt K .
\]
This gives \eqref{eq:atom-contract} for sufficiently large $C_0$ and then large $t$.
At the first level there are $O(KP)$ blocks to record. At all
later levels there are $O(KL)$ per level. Cut locations, sums
and interval lists fit within the same bound on the number of
records. The total logarithmic cost is
$O((t/M_0)L+KL^3)$, as asserted.

Start afresh with all sites active at each refinement. The initial
diameter is $O(tL^3)$, so $O(L)$ refinements leave diameter at
most $C\sqrt{KL}\,M_0\sqrt R+O(t^{-2})$. Relative to a fixed
member the sum of absolute differences in the whole interval is
at most $\sqrt P$ times this bound. Write $J=t/M_0$. Since
$M_0^2 R\ll J$, this last sum is
$O(\sqrt{L(K+J)J})+o(1)=O(\sqrt L(K+J))$.
The differences are integral. Recording all nonzero positions
and values costs $O(L^{3/2}(K+J))$. Summing the costs of the
refinements gives
\[
 \log B_n(R)\ll J L^2+K L^4
          \ll (t^2R)^{1/3}L^2+L^8.
\]
The initial grouping by the number of parts or the witness
costs only $O(L)$. This proves \eqref{eq:atom}.
\end{proof}

\section{Unipotent generic degrees}
\label{sec:generic}

Craven asks whether the largest multiplicity of a unipotent generic
degree for $\mathrm{GL}_n(q)$ tends to infinity, or even exceeds
two \cite[Question~3.8]{Craven}. Write $a(\lambda)=
\sum_{i\ge1}(i-1)\lambda_i$. The generic degree attached to
$\lambda\vdash n$ is
\[
 q^{a(\lambda)}
 \frac{\prod_{i=1}^n(q^i-1)}{\prod_{u\in\lambda}(q^{h(u)}-1)} .
\]
Thus two such degrees agree identically if and only if the
$a$-values and the hook multisets agree. Indeed the order at zero
recovers $a$, and after cancellation the order at a primitive
$j$th root of unity recovers the number of hooks divisible by $j$.
Descending in $j$ recovers all multiplicities.

\begin{theorem}\label{th:generic}
For every $\varepsilon>0$ and all sufficiently large $n$, at least
$n^{\log 2/\log 9-\varepsilon}$ distinct partitions of $n$ have the same
unipotent generic degree.
\end{theorem}

\subsection{Boundary polynomials}

For a partition $\lambda$ with occupied sites $\lambda_i-i$ put
\[
 P_\lambda(X)=\sum_{i\in\mathbb Z}(\eta_{i-1}-\eta_i)X^i,\qquad
 P_\lambda^*(X)=P_\lambda(X^{-1}).
\]
These Laurent polynomials have nonzero coefficients alternating
$+1,-1,\ldots,+1$ in increasing order of exponent, and
$P_\lambda'(1)=0$. Conversely these properties characterize the
polynomials of partitions. In fact the coefficient of $X^i$ in
$P_\lambda/(1-X)$ expanded at zero is $1-\eta_i$. Alternation
gives a binary sequence agreeing with the vacuum outside a finite
interval, and $P_\lambda'(1)$ is the excess particle count, by
subtracting the vacuum polynomial $1$ before dividing.

The product $P_\lambda P_\lambda^*$ determines the hook multiset
and conversely. An equivalent identity follows by taking $r=1$
and $(t_1,t_2)=(X,X^{-1})$ in the tangent character formula of
Nakajima and Yoshioka \cite[Theorem~2.11 and (2.14)--(2.15)]{NY}.
We give a direct verification. Put
$H_j=\sum_i(1-\eta_i)\eta_{i+j}$ for $j\ge0$. Then $H_0=0$ and
$H_j$ counts hooks of length $j$ for $j>0$. Expanding the product
in first differences gives
\[
  [X^j]P_\lambda P_\lambda^*=H_{j+1}-2H_j+H_{j-1}
                  \qquad(j\ge1).
\]
Recover $H_j$ backwards from its eventually zero tail. Conversely
symmetry gives the negative coefficients and the value at one
fixes the constant coefficient.

Write $C(\lambda)=\sum_{(i,j)\in\lambda}(j-i)$. Subtracting the
vacuum and summing along rows yields
\[
 P_\lambda(X)=1+(X+X^{-1}-2)
                       \sum_{(i,j)\in\lambda}X^{j-i},
 \qquad
 \log P_\lambda(e^z)=|\lambda|z^2+C(\lambda)z^3+O(z^4).
\]
In particular $P_{\lambda'}=P_\lambda^*$. The additional statistic
needed for a generic degree is precisely $C(\lambda)$, since
\[
 C(\lambda)=a(\lambda')-a(\lambda),\qquad
 \sum_{u\in\lambda}h(u)=|\lambda|+a(\lambda')+a(\lambda).
\]

\subsection{Three residue classes and equal content sums}

\begin{proof}[Proof of Theorem~\ref{th:generic}]
The idea is to conjugate several partitions independently. Each
conjugation preserves the hook multiset and reverses the sign of
the content sum. Passing through three residue classes multiplies
the next content sum by $27$. We first construct partitions whose
content sums compensate for these successive factors.

Let $u=(u_1,u_2,u_3)$ be a triple of integers of sum zero, distinct
modulo three. Define
\[
 P_u(X)=\frac{1-X}{1-X^3}\sum_{i=1}^3 X^{1+u_i}
       =\frac{\sum_i X^{u_i}}{X^{-1}+1+X}.
\]
The vacant positions are the three progressions
$1+u_i+3\mathbb Z_{\ge0}$, one in each residue class. Indeed these
give the expansion of $P_u/(1-X)$ at zero. Their union agrees with
the vacuum outside a finite set, and $P_u'(1)=0$, so $P_u$ is the
boundary polynomial of a partition. Also $P_{-u}=P_u^*$ and
\begin{equation}\label{eq:corecontent}
 [z^3]\log P_u(e^z)=\frac1{18}\sum_i u_i^3
                         =\frac{u_1u_2u_3}{6}.
\end{equation}

For every partition $\mu$ the product $P_u(X)P_\mu(X^3)$ is again
a partition polynomial. After division by $1-X$ we obtain the three
translated copies $1+u_i+3\mathcal H_\mu$ of the vacancy set
$\mathcal H_\mu$ in separate residue classes. The derivative at one
still vanishes. Moreover, we can recover the unordered triple and
$\mu$ from the product. For $r\in\{0,1,2\}$ write $1+u_i=r+3c_r$
for the unique index in this class. On writing its positions as
$r+3j$, the vacancies form $H_r=c_r+\mathcal H_\mu$ in the
$j$ coordinate. Since $\mathcal H_\mu$ has zero excess over the
vacuum,
\[
  \sum_{j\in\mathbb Z}
      \big(\mathbf1_{\{j\ge0\}}-\mathbf1_{\{j\in H_r\}}\big)=c_r .
\]
These integers determine the translations and thus the original
vacancy set.

We claim that for each fixed even $k\ge2$ we can take $k$ such
triples $u^{(j)}$, $0\le j<k$, with
\begin{equation}\label{eq:triples}
       \prod_{i=1}^3 u_i^{(j)}=-6M^3\,27^j
\end{equation}
for a common positive integer $M$. The following rational
construction provides the required powers of three. Write $v_3$
for the exponent of three in a nonzero rational number. Start at
$(x,y)=(-8,-8)$ on $y^2=x^3+576$. Given a point with
$v_3(x)=-2j$ and $v_3(y)=-3j$, put
\[
\begin{aligned}
 s&=\frac{3x^2}{2y}, & X&=s^2-2x, & Y&=-y+s(x-X),\\
 r&=\frac{Y-y}{X-x}, & x'&=r^2-x-X, & y'&=-y+r(x-x').
\end{aligned}
\]
Both new points $(X,Y)$ and $(x',y')$ lie on the curve. Substituting
a line of slope $d$ in the equation gives a cubic whose three
abscissae sum to $d^2$. The first line is tangent at $(x,y)$ and
the second joins $(x,y)$ to $(X,Y)$, and in each case we reverse
the sign of the last ordinate. Now $v_3(s)=1-j$ and
\[
 v_3(X-x)=v_3(s^2-3x)=1-2j,\qquad
 v_3(Y-y)=v_3(-2y+s(x-X))=-3j.
\]
In particular the denominators are nonzero. Thus $v_3(r)=-1-j$,
so $v_3(x')=-2(j+1)$ and $v_3(y')=-3(j+1)$ by the two formulas
on the second line. Iteration gives the points for all required $j$.

At point $j$ define three rationals by
\[
       a+b=-24/x,\qquad a-b=-y/x,\qquad c=24/x .
\]
Their sum is zero, $ab=(576-y^2)/(4x^2)=-x/4$, and $abc=-6$.
Since $v_3(a+b)=1+2j$ and $v_3(a-b)=-j$, multiplying all three
numbers by $3^j$ makes their denominators prime to three. The first
two are nonzero and opposite modulo three and the last is zero
modulo three. Taking $M$ to be a common denominator of these scaled
triples for $0\le j<k$, and multiplying them by $M$, proves
\eqref{eq:triples}.

For signs $\epsilon_i\in\{1,-1\}$ with $\sum_{i=0}^{k-1}\epsilon_i=0$
form a block
\[
       R(X)=\prod_{i=0}^{k-1}
            P_{\epsilon_i u^{(k-1-i)}}(X^{3^i}).
\]
The content sum is $-M^3 27^{k-1}\sum_i\epsilon_i=0$ by
\eqref{eq:corecontent}. All choices have identical $RR^*$ and
therefore identical hooks and size. They have the same span, the
difference between the highest and lowest powers of $X$, since
spans add and are unchanged by reversal. Each orientation has a
different nonzero content sum from its reverse, so the recovery
argument gives $\binom{k}{k/2}$ distinct blocks.

Write $B=3^k$ and denote the common block size and span by $n_*$
and $L_*$. Use $m$ blocks independently in
\[
      T(X)=\prod_{j=0}^{m-1}R_j(X^{B^j}).
\]
Applying the three-residue construction from the last factor to
the first, and recovering the choices in reverse order, gives
$\binom{k}{k/2}^m$ different partitions. All have the same hook
multiset and zero content sum, with common size and span
\[
       n_m=n_*\frac{B^{2m}-1}{B^2-1},\qquad
       L_m=L_*\frac{B^m-1}{B-1}.
\]
Here we used the coefficient of $z^2$ in $\log T(e^z)$ for size.

Finally put $H=L_m+1$ and take $\sigma$ with $H$ rows of length
$b+c$ and $H+1$ rows of length $b$, where $b,c\ge H$. The
consecutive nonzero exponents of $P_\sigma$ differ by at least
$H$. Hence $P_\sigma T$ consists of disjoint translates of $T$
with alternating signs, and its derivative at one vanishes.
It has size $n_m+(2H+1)b+Hc$. For $n\ge n_m+6H^2$ choose
$H\le b<2H$ in the required residue class modulo $H$ and solve
for $c\ge H$. Multiplication by $P_\sigma$ preserves distinctness,
equality of hook multisets and equality of content sums.

For fixed $k$ take $m$ largest with $n_m+6(L_m+1)^2\le n$.
Then $B^{2m}\asymp_k n$, so the multiplicity is at least a positive
constant depending on $k$ times
\[
  n^{\log\binom{k}{k/2}/(2k\log3)}.
\]
Since $\binom{k}{k/2}\ge 2^k/(k+1)$, the exponent tends to
$\log 2/\log 9$ as $k$ increases through the even integers.
Choosing $k$ first proves the assertion.
\end{proof}

\subsection{A polynomial upper bound for each hook multiset}

Let $\theta=1.324717\ldots$ be the positive root of
$\theta^3=\theta+1$ and put $\gamma=\log 2/(4\log\theta)$.

\begin{theorem}\label{th:mahler}
At most $O(n^\gamma)$ partitions of $n$ share any given hook
multiset. The same bound holds for the multiplicity of a generic
unipotent degree of $\mathrm{GL}_n$ and of a unipotent degree of
$\mathrm{GL}_n(q)$ for each prime power $q>2$. At $q=2$ the bound
$O(n^{\gamma+1/4})$ holds.
\end{theorem}

\begin{proof}
Fix a partition $\lambda$ in the family and multiply $P_\lambda$
by a power of $X$ to obtain a monic polynomial $F$ with constant
term one. The normalization loses no information, since
$P_\lambda'(1)=0$ determines the shift. The hook multiset fixes
$F(X)F(X^{-1})$, hence also the degree of $F$.

Factor $F$ into monic irreducibles over $\mathbb Z$. Pair each
factor with its reciprocal, normalized to be monic. The product
$F(X)F(X^{-1})$ fixes the multiplicity of every self-reciprocal
factor and the total multiplicity $e$ in every distinct pair.
Each such pair gives at most $e+1\le2^e$ choices. If $k$ is the
number of nonreciprocal factors with multiplicity, there are at
most $2^k$ choices in all.

The Mahler measure of a monic polynomial is the product of the
moduli of its roots outside the unit circle, with multiplicities.
By Smyth's theorem \cite{Smyth} each nonreciprocal factor has
measure at least $\theta$. On the other hand $F$ has $2r+1$
nonzero coefficients of modulus one, where $r$ is the number of
distinct positive parts of $\lambda$. Jensen's formula and the
quadratic mean bound give
\[
 \theta^k\le M(F)
    =\exp\int_0^1\log|F(e^{2\pi i x})|\,dx
    \le\left(\int_0^1|F(e^{2\pi i x})|^2\,dx\right)^{1/2}
    =\sqrt{2r+1}.
\]
Since $r(r+1)/2\le n$, the asserted bound follows.

For a fixed prime power $q$, the valuation at its characteristic
first determines $a(\lambda)$. Thus the integer
$\prod_j(q^j-1)^{H_j}$ is known. Descend in $j$ starting at $n$.
For $j\ge3$, a primitive prime divisor of $q^j-1$ determines
$H_j$ once all higher counts are known. By Zsigmondy's theorem
\cite{Zsig} the sole exception in this range is $q=2$, $j=6$.
In that case first specify $H_6$ separately. It has $O(\sqrt n)$
possible values, since within each group of equal rows only
the last six rows can contain such a hook, with at most one in
each row. Finally $H_1+H_2$ is determined by the total $n$,
and $(q-1)^{H_1}(q^2-1)^{H_2}$ determines $H_2$ by division by
$(q-1)^{H_1+H_2}$.

To sharpen the exceptional case compare two diagrams at $q=2$
with equal degrees. Write $u=\Delta H_6$ for their difference in
the number of hooks of length six. Since $2^6-1=3^2\cdot7$,
descending as above gives
\[
  \Delta H_3=-u,\qquad \Delta H_2=-2u,\qquad\Delta H_1=2u,
\]
with all other differences zero except at six. The boundary
identity evaluated at $X=-1$ now gives
\[
 \Delta(P_\lambda(-1)^2)=-8\sum_{j\ge1}(-1)^j\Delta H_j=16u .
\]
Thus the possible squares lie in an interval of length $O(\sqrt n)$,
which contains at most $O(n^{1/4})$ distinct integer squares.
Each fixes $H_6$ within the family. This gives the claimed bound.
\end{proof}

In particular the multiplicity of a generic unipotent degree and
the multiplicity of a hook multiset both have polynomial lower
and upper bounds, whereas a single product of hooks can be shared
by exponentially many diagrams on the $\sqrt n$ scale.

\section{The number of conjugacy class sizes}
\label{sec:classes}

The average multiplicity of a conjugacy class size has a different
scale from any one degree multiplicity. Write $C(n)$ for the number
of distinct class sizes in $\mathfrak S_n$, and $B(n)$ for the
number of multisets of primes whose sum is at most $n$, including
the empty multiset.

\begin{theorem}\label{th:classes}
For the symmetric group and also for the analogous count in the
alternating group,
\[
 \log C(n)=\log B(n)+O(n^{1/3})
    =\left(\frac{2\pi}{\sqrt3}+o(1)\right)
                                      \sqrt{\frac n{\log n}}.
\]
In particular the logarithm of the average multiplicity of a class
size in either group is
\[
 \pi\sqrt{2n/3}
   -\left(\frac{2\pi}{\sqrt3}+o(1)\right)\sqrt{\frac n{\log n}}.
\]
\end{theorem}

\begin{proof}
A cycle type with $m_i$ cycles of length $i$ has centralizer order
\[
                  z=\prod_i i^{m_i}\prod_i m_i!.
\]
The first product takes exactly $B(n)$ values. Indeed replacing a
composite part by its prime factors never increases the sum, and
any multiset of primes of sum at most $n$ can be padded with ones.
Unique factorization distinguishes the resulting products.

The second product takes at most $\exp(O(n^{1/3}))$ values.
Arrange the positive $m_i$ in nonincreasing order
$a_1\ge a_2\ge\cdots$, padded by zeros. By rearrangement,
\[
       n\ge\sum_j j a_j=\sum_j T_j(a_j-a_{j+1}),
                 \qquad T_j=j(j+1)/2.
\]
For $u>0$ the logarithm of the number of such sequences is at most
\[
    un+\sum_{j,k\ge1}\frac{e^{-ukT_j}}k
        \le un+C u^{-1/2}\sum_{k\ge1} k^{-3/2},
\]
by integral comparison. Take $u=n^{-2/3}$. The number of distinct
$z$ is at most $B(n)$ times the number of second factors, and
at least $B(n)$ divided by that number, since $z$ and the second
factor recover the first one. This proves the comparison.

For $\mathfrak A_n$, each centralizer order is either $z$ or $z/2$.
Conversely each type in $\mathfrak S_{n-2}$ extends to an even
type by adding two fixed points or a transposition. The centralizer
order in $\mathfrak A_n$ differs from the old one by one of
$O(n^2)$ possible factors, by the same formula. Also
$B(n)\le (1+n)B(n-2)$ by deleting one prime from any multiset
of sum above $n-2$. This proves the comparison in both groups.

We include the short prime partition estimate to fix the constant.
Let $Y$ be the total sum of a random multiset weighted by
$e^{-sY}$ with $s>0$. Prime multiplicities are independent geometric
variables, with partition function $Z(s)=\prod_p(1-e^{-sp})^{-1}$.
As $s\downarrow0$ the prime number theorem gives
\[
 \log Z(s)\sim\frac{\pi^2}{6s\log(1/s)},\qquad
 \mathbb E Y\sim\frac{\pi^2}{6s^2\log(1/s)},\qquad
 \operatorname{Var}Y=O(s^{-3}).
\]
For the first two formulas apply the prime number theorem to
$\sum_p F(sp)$ for $F(v)=-\log(1-e^{-v})$ and
$F(v)=v/(e^v-1)$ respectively. Both integrals over $(0,\infty)$
are $\pi^2/6$ by expansion. On compact subintervals the sums,
multiplied by $s\log(1/s)$, converge to the integrals. The primes
below $s^{-1/2}$ contribute $o(1)$ after this normalization.
For the remaining primes each dyadic range $v\le sp<2v$
contains at most $Cv/(s\log(1/s))$ terms, giving uniformly
negligible tails. For the variance, bound
$\sum_p p^2 e^{-sp}/(1-e^{-sp})^2$ by the sum over all positive
integers.

Put $s_0=\pi/\sqrt{3n\log n}$. The upper bound follows from
$B(n)\le e^{s_0n}Z(s_0)$. For the reverse bound fix
$\varepsilon>0$, take $s=(1+\varepsilon)s_0$ and write
$u=(1+\varepsilon)^{-2}$. The variance estimate gives
$Y/n\to u$ in probability. For each $0<\delta<u$,
\[
 B(n)\ \ge\ Z(s)e^{sn(u-\delta)}
                \mathbb P\{u-\delta\le Y/n\le1\}.
\]
Letting $\delta$ and then $\varepsilon$ tend to zero gives the
matching constant. Finally the number of classes in
$\mathfrak A_n$ is between $p(n)/2$ and $2p(n)$ by restriction
of characters, so the last assertion follows from the
Hardy--Ramanujan formula \cite{HR}.
\end{proof}

\section*{Acknowledgment}

I asked that we give priority to open problems with a record of
partial results and seek general statements beyond the first
examples. Here this led us to compare equal hook multisets, equal
products and equal character values on growing subgroups.

Astra, an AI assistant from OpenAI, selected the problems in
Craven's papers, developed the proofs, checked the arguments
in separate reviews and drafted the manuscript. For this revision
Astra developed and checked the rank-preserving refinement and
its application to the problem of Pak, Panova and Yeliussizov.

\end{document}